\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array,longtable}
\usepackage[a4paper,margin=29mm]{geometry}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{url}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\DeclareMathOperator{\rad}{rad}

\newcommand{\Q}{\mathbb Q}

\numberwithin{equation}{section}
\title[Beal's conjecture: a conditional proof and further reductions]{A Conditional Proof of Beal's Conjecture, with Geometric and Arithmetic Reductions}
\author{Yiran Yao}
\hypersetup{pdfauthor={Yiran Yao},pdftitle={A Conditional Proof of Beal's Conjecture, with Geometric and Arithmetic Reductions}}
\date{8 December 2026. Version 1.4.}
\begin{document}
\begin{abstract}
We prove Beal's conjecture under the explicit hypothesis
$c\le3300\operatorname{rad}(abc)^{9/7}$ for coprime positive
integers $a+b=c$. The proof combines published signature exclusions
with an exact reduction to $2548$ signatures and a complete finite
search of $1464290732$ base pairs. More precisely, any primitive Beal
counterexample must strictly violate this radical bound. We then
develop geometric and arithmetic reductions aimed at removing the
hypothesis. For the actual primitive factor of a four-point cyclic
Jacobian we prove $h_F(A)/\dim A\ge H/48-4\log(4N)$, uniformly
in the reduced exponents. Published logarithmic estimates yield
effective finiteness in explicit ranges of the varying prime support,
and a joint multiplicity argument gives the radical constant
$\Gamma=0.558068\ldots$. Six marked CM elliptic curves admit a
common untwisting extension of degree dividing $144$ over
$\Q(\zeta_{12})$; their first-level class-group obstructions control
the full valuation mass outside a precisely defined exceptional set.
Mixed Hodge signatures impose growing coefficient-field requirements
on a possible descent. Each result is placed in a route from a
hypothetical Beal counterexample to a height bound or contradiction.
We state the remaining upper-height, exceptional-support and finite
exclusion obligations explicitly. The displayed radical hypothesis
remains unproved, so the unconditional Beal problem remains open in
this work.
\end{abstract}
\maketitle
\tableofcontents
\clearpage
\section{Beal's conjecture and the main conditional theorem}
\label{sec:introduction}

The objective of this work is to prove Beal's conjecture: if positive
integers $X,Y,Z$ and integers $u,v,w\ge3$ satisfy
\[
 X^u+Y^v=Z^w,
\]
then $\gcd(X,Y,Z)>1$. We complete a proof under a specific numerical
radical hypothesis, and then organize the geometric and arithmetic
results obtained in pursuing an unconditional proof around the exact
steps that remain. The auxiliary results are presented as parts of
this Beal programme, with their independent applications retained.

For an integer $n>0$, let $\rad(n)$ be the product of its distinct
prime divisors. The principal hypothesis, denoted $\mathrm{NR}_{3300}$, is
\begin{equation}\label{eq:NR3300}
 \begin{gathered}
 \text{For all positive }a,b,c\text{ with }a+b=c\text{ and }\gcd(a,b)=1,\\
 c\le3300\,\rad(abc)^{9/7}.
 \end{gathered}
\end{equation}
This is a displayed, unproved assumption on ordinary primitive abc
triples. It is not a numerical constant supplied by the ordinary abc
conjecture, and is not identified with Baker's factorial-form inequality.

\begin{theorem}[Conditional Beal theorem]\label{thm:conditional-beal}
Assume \eqref{eq:NR3300}. Then Beal's conjecture holds: every equation
$X^u+Y^v=Z^w$ in positive integers with $u,v,w\ge3$ satisfies
$\gcd(X,Y,Z)>1$.
\end{theorem}

\begin{proof}[Proof, with the finite argument given in Section~\ref{app:numerical-radical}]
If a counterexample had a unit base, the Catalan--Mih\u{a}ilescu
reduction below would exclude it. Otherwise it gives a primitive sum
of three nontrivial powers. Theorem~\ref{thm:numerical-radical} proves
that every such sum satisfies
$c>3300\rad(abc)^{9/7}$, contradicting \eqref{eq:NR3300}.
The complete proof of that strict inequality, including the finite
range and its exact replay, occupies the next section.
\end{proof}

The conditional proof has a single stated conjectural input,
\eqref{eq:NR3300}. Its other inputs are the published classifications
listed in Section~\ref{app:numerical-radical} and the finite computation
supplied with this paper. It uses neither a CM hypothesis nor the
upper-height targets discussed later. In particular, a gap in a
proposed unconditional route is not a gap in the implication of
Theorem~\ref{thm:conditional-beal}.

The actual proved obstruction is pointwise: a primitive Beal
counterexample must have
\begin{equation}\label{eq:remaining-radical-region}
 c>3300\rad(abc)^{9/7}.
\end{equation}
It follows that \eqref{eq:NR3300} need only hold on the class of
primitive three-power sums for the conditional conclusion. This
restricted version is an exact closing condition, not an additional
result: after the strict obstruction has been proved, it is logically
equivalent to emptiness of that class. Our main theorem therefore
states the independently formulated hypothesis on all primitive abc
triples. The goal of the subsequent reductions is to remove the need
for this hypothesis, or to exclude the remaining region
\eqref{eq:remaining-radical-region} by another argument.

\subsection{Primitive candidates and reductions}

A hypothetical counterexample can be written as
\begin{equation}\label{eq:main-equation}
 \begin{gathered}
 a_1=x_1^{n_1},\quad a_2=x_2^{n_2},\quad a_3=x_3^{n_3},\quad a_1+a_2=a_3,\\
 \gcd(a_1,a_2)=1,\qquad x_i>1,\quad n_i\ge3.
 \end{gathered}
\end{equation}
Set $H=\log a_3$ and $R=\rad(a_1a_2a_3)=\rad(x_1x_2x_3)$.
Any prime dividing two of the three terms divides the third, so
primitivity is equivalent to pairwise coprimality of the terms and
also of the bases.

The condition $x_i>1$ loses no case. A unit input would give two
consecutive nontrivial perfect powers. The Catalan--Mih\u{a}ilescu
theorem \cite{Mihailescu2004} leaves only $8$ and $9$, which cannot
both have exponents at least three. Two unit inputs cannot have a
power of exponent at least three as their sum; a unit output is
impossible for positive inputs.

Every exponent at least three has an odd prime divisor or is divisible
by four. Replacing each exponent by such a divisor and absorbing the
quotient into the base preserves the three terms, $R$, and
primitivity. We call the resulting ordered triple a \emph{reduced
signature}; its entries are odd primes or four. A diagonal signature
is excluded by Fermat's last theorem
\cite{Wiles1995,TaylorWiles1995}. The remaining shapes, up to
permutation and with distinct displayed odd primes unequal, are
\[
 (p,q,r),\quad(4,p,q),\quad(p,p,q),\quad(p,p,4),\quad(4,4,p).
\]
Sorting a signature is a classification device. All three positions
of the largest term must still be covered. The finite proof below
keeps these positions through signed power tests.

\subsection{The completed proof and the unfinished proof problem}

The proof of Theorem~\ref{thm:conditional-beal} proceeds from an
arbitrary counterexample, not from an a priori exponent cutoff.
Classical exclusions first give
$1/n_1+1/n_2+1/n_3\le71/105$. The numerical hypothesis then gives
$a_3<10^{27}$, so the reduced exponents are at most $89$. Exact
bounds for each signature produce $2548$ rows, of which $117$ have
nonempty search ranges. Exhausting those ranges gives $44$ exact
power hits and no primitive hit. The proof and the verification
boundaries are stated in full in the next section.

Sections~\ref{sec:proof-routes}--\ref{sec:scope} address the next
question: which independently provable arithmetic statements could
replace \eqref{eq:NR3300}? The geometric route compares $H$ with the
stable Faltings height of the actual primitive cyclic Jacobian factor.
The support route uses logarithmic forms with a changing set of
primes. The elliptic route measures the full prime multiplicities
left outside a first-level class-group obstruction set. The Hodge
analysis tests a proposed descent to coefficient fields of bounded
degree. These routes are not yet a combined unconditional proof.
We state their exact completion obligations in
Section~\ref{sec:scope}, including coverage of all candidates and
exclusion of any bounded remainder.

For a fixed hyperbolic signature, Darmon--Granville
\cite{DarmonGranville1995} gives finiteness. Varying all three
exponents requires uniform control, and finiteness by itself does not
prove that the finite set is empty. This distinction explains both the
height work and the exact finite terminal of our conditional proof.

\subsection*{Author's note: motivation and timing}

I had previously set the Baker-dependent route aside because I regarded
Baker's explicit factorial-form abc inequality as too strong an unproved
hypothesis to be a promising starting point for an unconditional proof of
Beal's conjecture. I therefore did not pursue further verification of that
conditional argument at the time, and redirected the investigation toward
alternative approaches. On the morning
of 8 December 2026 (Singapore time), I read Levent Alp\"oge's
announcement of claimed results on the abc conjecture, obtained with
a colleague using Claude extensively \cite{Alpoge2026Announcement}.
At the time of writing, I have not examined a complete proof of those
claims, and the announcement does not establish the particular
numerical inequality \eqref{eq:NR3300} required here. Nevertheless,
if the announced results eventually yield that inequality, or another
bound strong enough to imply it on primitive three-power sums, the
conditional theorem in this paper would give Beal's conjecture.
This possibility prompted me to make the existing work public now.

In reviewing recent work that morning, I also encountered two closely
related preprints by Younso and R\'o\.{z}a\'nski
\cite{Younso2026v2,Rozanski2026v1}. In particular, Younso's revised
version gives a numerical abc-to-Beal implication using a closely
related finite-search strategy. The mathematical overlap is discussed
below; I make no claim to public priority based on earlier private
research. I have retained the results from the other attempted routes,
including precise obstructions and the steps that remain open, in the
hope that they will be useful in further work on Beal's conjecture or
related Diophantine problems. Perhaps the next researcher to put
these results to use will be human, although, given the origins of
this project, another AI system may be the more likely candidate.
Either outcome would be welcome.
This first public manuscript was assembled on a compressed schedule;
its organization and exposition may benefit from further revision.
Corrections and independent mathematical scrutiny are particularly
welcome.

\subsection{Relation to existing work}

Younso's revised preprint \cite{Younso2026v2} and R\'o\.{z}a\'nski's
preprint \cite{Rozanski2026v1} give Beal implications from Baker's
explicit abc inequality. The checked versions are Hexagon records
2612.00605v2 and 2612.00637v1, both available by 7 December 2026;
these identifiers are cited as Hexagon identifiers. Their main
arithmetic proofs are not inputs to Theorem~\ref{thm:conditional-beal}.

Younso's v2 also gives a separate implication from
$c\le1024\rad(abc)^{5/4}$ using classical signature exclusions and
finite signed searches. The numerical-envelope method of our main
proof is of the same kind and is credited accordingly. Our verified
envelope $3300R^{9/7}$ is pointwise larger for $R>1$, and its
classical dependency list and finite replay are given explicitly.
This compares the two numerical hypotheses only. We have not proved
that Baker's factorial-form inequality implies
\eqref{eq:NR3300}; the two main hypotheses must not be interchanged.

Before encountering these preprints, our AI-assisted investigation had
independently developed a conditional route from Baker's explicit abc
inequality to Beal's conjecture. An internal research note dated
24 November 2026 records the claimed full implication, together with
signature reductions and finite arithmetic arguments. Some components
of that route overlap with the subsequent public preprints. Further
verification of the original proof dependencies and computational
certificates was not pursued to completion, for the reason stated in the
author's note above. We therefore do not present that earlier route as
an independently certified theorem in this manuscript. Our emphasis is
instead on the separately verified numerical implication and on tools
for pursuing an unconditional proof. Private research dates are not used
to assert public priority.

The subsequent tools have distinct antecedents. De Jong--R\'emond
\cite{DeJongRemond2011} and Javanpeykar--von K\"anel
\cite{JavanpeykarVonKanel2014} develop effective height methods for
cyclic covers. Our comparison concerns a specified primitive factor
in a variable composite-degree family, with a uniform logarithmic
error. The support results use Stewart--Yu \cite{StewartYu2001},
B\'erczes, Bugeaud, Gy\H{o}ry, Mello, Ostafe and Sha
\cite{BBGMOS2025}, and Gy\H{o}ry \cite{Gyory2019}. The joint
multiplicity refinement builds on Pasten
\cite{Pasten2018,Pasten2023}; related subsequent work includes
\cite{CuevasPasten2025,Pasten2026}. The relation between unramified
elliptic Kummer extensions and class-group representations appears,
for example, in Dainobu \cite{Dainobu2024}. Cyclic-cover Hodge
multiplicities are recalled from Moonen \cite{Moonen2010}.

Pasten's preprint of 1 December 2026 \cite{Pasten2026December}
states $\log\log c\ll\log R/\log\log R$. Combined with our
$N\ll H^2\log(2N)$, this implies qualitative finiteness under
$R\le TN^A$ for fixed $T,A>0$: unbounded $N$ would give
$\log H=o(\log N)$, contrary to that product estimate, while
bounded $N$ bounds $R$ and then $H$. The same holds under
$W\le TN^A$ for the external support $W$, since $R\le2NW$.
We do not extract effective constants or use that new preprint as an
effective input. It does not provide the missing numerical hypothesis
of Theorem~\ref{thm:conditional-beal}.

\subsection{Conventions and evidence}

All logarithms are natural. For a nonzero rational $z$, $v_\ell(z)$
is normalized by $v_\ell(\ell)=1$, and $h(z)$ is the absolute
logarithmic Weil height. An effective constant is one for which the
stated inputs give an algorithm to determine it; an explicit constant
is numerically specified. Neither term promises a feasible search.

The mathematical proofs in the later sections are independent of the
finite search used in Theorem~\ref{thm:conditional-beal}. Their
symbolic and small-grid checks are diagnostic supplements. The
complete finite enumeration is a proof input only in the stated
numerical reduction. No Lean formalization of this manuscript is
claimed.

\section{Proof of the conditional Beal theorem}
\label{app:numerical-radical}

This section supplies the full finite argument required for
Theorem~\ref{thm:conditional-beal}. Its method is the numerical
abc-envelope reduction also used in Younso's v2
\cite{Younso2026v2}. The larger envelope and the explicit conservative
dependency list below distinguish the present calculation. No theorem
from the recent conditional Beal preprints is used as an arithmetic
input.

\begin{theorem}\label{thm:numerical-radical}
Every primitive positive solution
$a_1=x_1^{n_1}$, $a_2=x_2^{n_2}$, $a_3=x_3^{n_3}$,
$a_1+a_2=a_3$, $n_i\ge3$, satisfies
\[
 a_3>3300\,\rad(a_1a_2a_3)^{9/7}.
\]
The theorem uses the classical classifications listed below and the
exact finite computation supplied with this paper.
\end{theorem}

\begin{corollary}\label{cor:restricted-radical-beal}
If the inequality $c\le3300\rad(abc)^{9/7}$ holds for every primitive
positive sum in which all three terms are nontrivial powers of exponent
at least three, then Beal's conjecture holds. A universal inequality on
all primitive positive abc triples would suffice, but is not needed for
this implication.
\end{corollary}

\subsection{Classical input, including signs}

After the reductions in Section~\ref{sec:introduction}, sort the
exponents as $i\le j\le k$. The following exclusions are used for
every additive position of the three terms:
\begin{enumerate}
\item Diagonal reduced signatures are excluded by Fermat's last theorem.
\item $(3,3,n)$ for $3\le n\le10^9$ is excluded by
Chen--Siksek \cite[Theorem~2]{ChenSiksek2009}. Their signed cubes
allow each position of the $n$th power.
\item $(3,4,4)$ is excluded by the classical equations
$x^4\pm y^4=z^3$, with an account and precise historical references in
\cite[\S5]{BennettChenDahmenYazdani2015}.
\item $(3,4,5)$ is excluded by the full signed classification of
$x^3+y^4+z^5=0$ in \cite[Theorem~1.1]{SiksekStoll2012}.
\item $(3,4,7)$ follows from \cite[Theorem~1.1]{PoonenSchaeferStoll2007}.
In their complete nonzero solution list for $x^2+y^3=z^7$, the
absolute values of the square-term base are
\[
 3,\quad71,\quad2213459,\quad15312283,\quad21063928,
\]
none of which is a square.
The zero and unit solutions cannot produce three nonunit powers.
The two odd exponents absorb the signs when the fourth power changes
position.
\item $(3,5,5)$ follows from Poonen
\cite[Theorem~2 and \S4]{Poonen1998}, with the modularity hypothesis
discharged by \cite{BCDT2001}. The fifth powers are odd, so the signed
equation covers all needed positions.
\item $(4,4,5)$ follows from both signs in Bruin
\cite[Theorems~1.1--1.2]{Bruin2003}. The nonzero solutions of
$x^2-y^4=z^5$ have $|x|=7$ or $122$, neither a square, and
$x^2+y^4=z^5$ has no nonzero primitive solutions.
\end{enumerate}
These are cited published results. We do not claim to have rerun the
computations internal to those classifications.

Every remaining signature has
\begin{equation}\label{eq:num-S}
 s:=1/i+1/j+1/k\le S:=71/105.
\end{equation}
Indeed, a violation can only have smallest pair $(3,3)$ with
$k<105$, $(3,4)$ with $k=4,5,7$, $(3,5)$ with $k=5$, or
$(4,4)$ with $k=4,5$. The preceding list excludes them all.
This argument does not exclude the unbounded $(3,3,n)$ family before
a global cutoff has been proved.

\subsection{A finite list of signatures from the pointwise hypothesis}

Suppose, toward a contradiction, that the asserted strict inequality
fails for one solution. Put $M=a_3$ and $R=\rad(a_1a_2a_3)$.
Since the two inputs are smaller than $M$,
\[
 R\le x_1x_2x_3<M^s\le M^{71/105}.
\]
The assumed $M\le3300R^{9/7}$ gives
\[
 M<3300^{245/32}<10^{27},
\]
where the second inequality is checked by
$3300^{245}<10^{864}$. Every reduced exponent is at most $89$,
because its term is at least $2^k$ and $2^{90}>10^{27}$.
The previously unbounded two-cube family is now inside
Chen--Siksek's range.

There are $24$ allowed reduced labels, consisting of four and the odd
primes at most $89$. Their sorted triples, after the exclusions above,
give $2548$ signatures. This is a complete finite set, obtained after
the global cutoff; the initial cutoff does not assume this enumeration.

To shorten the search one can keep the ratio of the two inputs.
If those inputs have exponents $r,s$, put $t=a_1/M$. Then
\[
 R\le M^{1/i+1/j+1/k}t^{1/r}(1-t)^{1/s}
 \le M^{1/i+1/j+1/k}F(r,s),
\]
where
\[
 F(r,s)=\left(\frac{s}{r+s}\right)^{1/r}
         \left(\frac{r}{r+s}\right)^{1/s}.
\]
The function $F$ is nondecreasing in each exponent: its defining
maximum is a pointwise nondecreasing function when either reciprocal
exponent decreases. Therefore every additive position of a sorted
signature is bounded using $F(j,k)$.

Put $\ell=\operatorname{lcm}(i,j,k)$ and
$D=7\ell-9(\ell/i+\ell/j+\ell/k)>0$. Raising to integer powers gives
the exact bound
\begin{equation}\label{eq:num-integer-bound}
 M^D\le
 \frac{3300^{7\ell}k^{9\ell/j}j^{9\ell/k}}
 {(j+k)^{9\ell/j+9\ell/k}}.
\end{equation}
For the six signatures displayed below the generator takes the integer part of
this $D$th root using integer arithmetic. For the other signatures it
uses the convenient enlarged bound
\[
 B=10^{\left\lceil\frac{88}{25d}\right\rceil},
 \qquad d=1-\frac97(1/i+1/j+1/k),
\]
which follows from $3300^{25}<10^{88}$. The generator selects the
exact-root formula when $20d<88/25$, and the enlarged bound
otherwise. The largest permitted term is
\begin{equation}\label{eq:num-max-height}
 M\le87720072441037562369330182<10^{26}.
\end{equation}
All $2548$ rows and their bounds are recorded in
\texttt{all\_bounds.json}; no floating-point logarithm is used to
produce these integer cutoffs.

\begin{center}
\small
\begin{tabular}{cl}
\toprule
Signature & Inclusive bound $B$ on the largest term\\
\midrule
$(3,5,7)$ & $87720072441037562369330182$\\
$(3,4,11)$ & $40039442799517815298123484$\\
$(3,4,13)$ & $42365930204869829942765$\\
$(4,5,5)$ & $298322908229057651035$\\
$(3,4,17)$ & $49766850892815471455$\\
$(4,4,7)$ & $28464252427492862411$\\
\bottomrule
\end{tabular}
\end{center}

\subsection{Exact enumeration and its coverage}

For each surviving row $(i,j,k,B)$ put
$n=\lfloor B^{1/j}\rfloor$ and $m=\lfloor B^{1/k}\rfloor$.
Enumerate every pair
\[
 2\le y\le n,\qquad2\le z\le m.
\]
If $j=k$, use $y<z$; equality gives a nonprimitive triple and the
reverse ordering repeats the same tests. Test whether either
\[
 y^j+z^k\le B\quad\hbox{or}\quad |y^j-z^k|
\]
is an exact $i$th power of a base at least two. For a sum the size
test is required; for a difference the two enumerated terms already
bound the maximum. A hit is primitive exactly when $\gcd(y,z)=1$:
a prime dividing any two of the three power bases must divide the
third. These sum and absolute-difference tests cover every possible
position of the $i$th power, including $i=4$.

The exact count for a row is $(n-1)(m-1)$ if $j\ne k$ and
$(n-1)(n-2)/2$ if $j=k$. There are $117$ nonempty rows, with
\[
 \boxed{1464290732\text{ base pairs},\quad44\text{ exact power hits},
        \quad0\text{ primitive hits}.}
\]
The remaining $2431$ signatures have no admissible pair after the
height cutoff. This proves Theorem~\ref{thm:numerical-radical}, subject
to the supplied finite replay.

The primary verifier uses unsigned $128$-bit integers, complete power
residue tables as necessary filters, and integer bisection for exact
roots. Every searched term is less than $10^{27}$ and every sum is
less than $2\cdot10^{27}$, well below its integer capacity.
Multiplication in root tests is checked against the target before it
is performed. A second build uses a different sieve and integer Newton
iteration, with an exact floor-root postcondition. Both builds give
the same list of $44$ hits. They share the enumeration code and are
therefore described as two exact-root replays, not as independently
formalized proofs. A separate Python arbitrary-precision small-box
oracle checks the signed enumeration and detects $165$ known exact
hits, including $50$ primitive hits in control signatures that allow
exponent two. The full manifest validator detects truncated or
omitted rows before execution.

The complete search took about $27.3$ and $26.9$ seconds in the two
builds on the recorded execution environment. These are measured
times for this particular finite calculation. They are not estimates
for any of the much larger height bounds in the main text.

\begin{remark}
Younso's v2 numerical implication uses $1024R^{5/4}$ and reports
$85$ nonempty rows and $12552511$ base pairs. The envelope
$3300R^{9/7}$ is pointwise larger for $R>1$, so the sufficient
inequality in our corollary is weaker. Our proof uses a different,
conservative collection of classical exclusions and a larger finite
search. This comparison is limited to those numerical-inequality
statements; it neither proves their universal hypotheses nor orders
the two main Baker-dependent proofs by strength. This numerical proof is
independent of the unrefereed signature classifications used in those
main proofs.
\end{remark}

\section{How the remaining results serve an unconditional Beal proof}
\label{sec:proof-routes}

Theorem~\ref{thm:conditional-beal} is complete under its displayed
hypothesis. An unconditional proof must additionally rule out the
remaining region \eqref{eq:remaining-radical-region}. This section
specifies how the tools proved below enter that task. Throughout,
``candidate'' means a hypothetical solution of
\eqref{eq:main-equation}; it does not mean a numerically observed
counterexample.

\subsection{A common route from a counterexample to a contradiction}

There are two possible ways to close the argument. One is to establish
the numerical radical hypothesis, with any exceptional triples treated
separately. The other is to obtain an unconditional height bound from
the special arithmetic of three simultaneous powers and then exclude
the bounded remainder. In the latter approach the logical steps are
\[
 \begin{gathered}
 \text{arbitrary primitive Beal candidate}\\
 \Longrightarrow\text{uniformly controlled arithmetic or geometric data}\\
 \Longrightarrow H\le B\text{ for an explicit }B\\
 \Longrightarrow\text{complete finite exclusion}\\
 \Longrightarrow\text{contradiction}.
 \end{gathered}
\]
The middle implications must apply to every candidate, either by one
uniform argument or by a proved cover of cases. A theorem for a
restricted support, a CM specialization, or a fixed minimum exponent
does not by itself establish such coverage. Likewise, an effective
height bound supplies a finite decision problem, not its negative
answer. Section~\ref{app:numerical-radical} is an example where both
the bound and the entire finite exclusion have actually been supplied.

\subsection{The geometric route: control the height of the same object}

For every non-diagonal reduced signature, Section
\ref{sec:uniform-geometric-height} constructs an actual abelian
subvariety $A$ of a four-point cyclic Jacobian and proves
\[
 \frac{h_F(A)}{\dim A}\ge\frac H{48}-4\log(4N).
\]
Its role is to transfer a future arithmetic upper bound for $A$ to an
upper bound for the height of the original power equation.
Corollary~\ref{cor:height-reduction} carries this out under a fixed
logarithmic upper bound. Proposition~\ref{prop:subpower-height-reduction}
shows that a power saving below $\sqrt N$ already suffices, using the
independent exponent-product estimate from logarithmic forms.

The missing upper bound must use the arithmetic of the three powers.
The geometric lower bound itself holds for all primitive positive sums
$a+b=c$. Even for a fixed signature, those unrestricted rational
parameters $a/c$ have unbounded height. Thus a general upper bound
depending only on $N$ cannot be obtained from this family of covers
without an additional restriction on its arithmetic specializations.

One possible organization separates geometrically CM and non-CM
factors. The CM branch requires an upper-height theorem for the actual
endomorphism order, or a quantified comparison with a model to which
the desired CM formula applies. The non-CM branch requires a different
arithmetic input; no upper bound follows just from failure of CM.
The present lower bound covers all five reduced shapes listed in the
introduction. The three Hodge families treated later do not replace
that full list.

\subsection{The support and elliptic routes: control what is left over}

Section~\ref{sec:varying-support} proves
\[
 N<C_2H^2\log(2N),\qquad
 R\gg_{\rm eff}\frac{N^{3/2}}{\log(2N)^{21/2}}.
\]
It then turns an upper restriction on the external support
$W=\prod_{\ell\mid abc,\,\ell\nmid2N}\ell$ into an effective
height bound. The task for a Beal proof is to establish such an upper
restriction on the candidates assigned to this branch, or to show
that candidates violating it fall into another controlled branch.
Section~\ref{sec:multiplicity-groups} adds simultaneous constraints
on multiplicity groups and prime sizes. Those constraints may be used
in a contradiction or in a finite sieve; they do not bound $H$ alone.

Sections~\ref{sec:auxiliary-kummer}--\ref{sec:full-valuation-terminal}
develop a more structured version of this programme. The six actual
marked elliptic curves give local divisibility and first-level
class-group obstructions. Theorem~\ref{thm:mass-obstruction} controls
the full valuation mass outside the double-obstruction set $S_f$:
\[
 M_S\le12\log((H+3)/\delta_0),\qquad
 \delta_0=4^{-20\,000\,000}.
\]
Corollary~\ref{cor:st-classgroup} then proves an effective height bound
if the remaining weighted support satisfies
\[
 \mathcal W(S_f)\le
 \frac{TH}{(1+\log H)^{2+\eta}}
\]
with fixed effective $T,\eta>0$. This identifies the missing
arithmetic estimate on the primes where both obstructions survive.
It also explains why replacing full valuations by a radical, or
replacing the actual division fields by the common untwisting field,
would leave an unproved implication in the route.

\subsection{The Hodge results constrain a possible descent}

Section~\ref{sec:mixed-field} does not give another direct exclusion
of Beal candidates. It determines necessary coefficient fields for a
proposed descent of the trace-zero adjoint Hodge structure. For
distinct odd primes $p<q<r$ it gives
\[
 [F_{\rm mix}:\Q]\ge(r-1)/4.
\]
If an independent arithmetic argument on actual candidates supplied a
descent to a coefficient field of degree at most $D$, this would force
$r\le4D+1$. No such uniform descent is established here. The present
result instead shows the growth that an approach using changing
coefficient fields must accommodate. It is not a statement about the
field of definition of the curve or abelian variety, and it does not
assert that descent to $F_{\rm mix}$ exists.

\subsection{What is available to continue the proof}

The later sections provide proved inputs with complete definitions,
quantifiers and dependencies. Section~\ref{sec:scope} separates the
remaining proposed inputs from those theorems and states what each
would accomplish. A future argument can therefore replace or complete
a particular step without assuming that the rest of an unfinished
route has already been proved. The goal of this organization is an
unconditional Beal proof; the current completed claim is the
conditional theorem and its exact numerical obstruction.

\section{A uniform lower bound for the primitive Faltings height}
\label{sec:uniform-geometric-height}

Let $n_1,n_2,n_3$ be odd primes or $4$, not all equal. Put
$N=n_1n_2n_3$ and $u_i=1/n_i$. Define
\[
 (\beta_0,\beta_1,\beta_t,\beta_\infty)
 =\frac12(1+u_1-u_2-u_3,
 1-u_1+u_2-u_3,
 1+u_1+u_2+u_3,
 1-u_1-u_2+u_3).
\]
All four numbers are in $(0,1)$ and have sum two. Let $L$ be their
least common denominator and $m_i=L\beta_i$. Then
$n_i\mid L$ for every $i$, and $L\mid 2\operatorname{lcm}(n_1,n_2,n_3)$,
so $L\le2N$.
Minimality of $L$ also gives $\gcd(L,m_0,m_1,m_t,m_\infty)=1$,
so the resulting cyclic cover is connected.

Let $a,b,c$ be positive integers with $a+b=c$ and
$\gcd(a,b,c)=1$. Set $t=a/c$ and $H=\log c$; thus $0<t<1$.
Let $C$ be the smooth projective model of
\[
 y^L=x^{m_0}(x-1)^{m_1}(x-t)^{m_t}.
\]
Write $J_C=\operatorname{Jac}(C)$. For its deck action $T$, let $e_L$
be the rational idempotent selecting characters of exact order $L$,
and set $A=\operatorname{im}(Le_L)\subseteq J_C$.
The polynomial $Le_L$ has integer coefficients in $T$ (the
coefficients are Ramanujan sums), and the projector is invariant
under $T\mapsto T^v$, $v\in(\mathbb Z/L\mathbb Z)^\times$.
In particular $A$ is defined over $\mathbb Q$.
Its dimension is $g=\varphi(L)$, since each primitive character has
rank two in $H^1(C,\mathbb C)$.
Let $\lambda_A$ be the restriction of the canonical principal
polarization of $J_C$.

We use the absolute stable Faltings height with the following
metric convention. After a finite extension $K/\mathbb Q$ over which
$A$ has semistable reduction, take the Arakelov degree of
$\det e^*\Omega^1_{\mathcal A/\mathcal O_K}$, divided by $[K:\mathbb Q]$.
For a top form $\omega$ at a complex embedding the metric is
\[
 \|\omega\|_F^2=
 \frac{i^{g^2}}{2^g}\int_{A(\mathbb C)}\omega\wedge\overline\omega.
\]
This definition is independent of the semistable extension. A
convention with $(2\pi)^g$ in place of $2^g$ adds
$(g/2)\log\pi$ to this height. All logarithms below are natural.

\begin{theorem}\label{thm:uniform-geometric-height}
With the definitions above,
\begin{equation}\label{eq:uniform-geometric-height}
 \frac{h_F(A)}g\ge\kappa H-\frac32\log L-\log(10^4)
 \ge\frac H{48}-4\log(4N).
\end{equation}
Here, writing $b(h)=(-1)^{\omega(h)}\operatorname{rad}(h)/h^2$
for $h\ge1$, with $b(1)=1$,
\begin{equation}\label{eq:kappa-all}
 12\kappa=1-\sum_{i\in\{0,1,t,\infty\}}
 b(\operatorname{den}\beta_i)+\sum_{i=1}^3 b(n_i).
\end{equation}
Up to permutation the five cases are as follows; distinct displayed
odd primes are unequal.
\[
\begin{array}{c|c|c}
 (n_1,n_2,n_3)&L&12\kappa\\\hline
 (p,q,r)&pqr&1-1/p-1/q-1/r+4/(pqr)\\
 (4,p,q)&8pq&7/8-1/p-1/q+1/(8pq)\\
 (p,p,q)&pq&(1-2/p)(1+1/q)\\
 (p,p,4)&8p&15/16-33/(16p)\\
 (4,4,p)&4p&(3/4)(1+1/p)
\end{array}
\]
The bound does not assume that $a,b,c$ are powers, or that $A$
has complex multiplication.
\end{theorem}

\begin{proof}
We work over a finite extension over which the curve has a regular
semistable model, $A$ has semistable reduction, and the finitely many
fractional powers of $t$ and $1-t$ used below exist. Enlarge it to
contain a point of $C$ if necessary. This also ensures the degree-one
divisor hypothesis in the comparison of curve differentials with
N\'eron differentials. No bound for this extension is used: each
finite-place contribution and the height itself is normalized by its
degree.

For $j\in(\mathbb Z/L\mathbb Z)^\times$ put
$\alpha_i=\{j\beta_i\}$ and $d_j=\sum_i\alpha_i-1$.
Each $\alpha_i\in[1/L,1-1/L]$, and $d_j\in\{0,1,2\}$.
The $j$-eigenforms have basis
\[
 \eta_{jk}=x^k\prod_{i\in\{0,1,t\}}(x-a_i)^{\lfloor j\beta_i\rfloor}
             \frac{dx}{y^j},\qquad 0\le k<d_j,
 \quad(a_0,a_1,a_t)=(0,1,t).
\]
The local order at every branch point and at infinity proves
regularity. Conversely, dividing another form in that eigenspace by
$\eta_{j0}$ gives a rational function of $x$; regularity at finite
points makes it a polynomial, and the order at infinity bounds its
degree by $d_j-1$. This also proves emptiness for $d_j=0$.
Since $d_j+d_{-j}=2$, the wedge $\eta$ of these forms, restricted
to $A$, contains $g$ factors and is nonzero. The restriction is
an isomorphism on the primitive part of the space of differentials.

\emph{Finite places.}
At the generic point $\xi$ of any component of a regular
semistable special fiber, a uniformizer $\pi$ of the base is also
a uniformizer at $\xi$. For a rational function $x-a_i=\pi^m v$
with $v$ a unit, relative differentiation gives
$dx=\pi^m dv$. Thus, in the relative dualizing line,
$v_\xi(dx)\ge v_\xi(x-a_i)$. This remains valid in residual
characteristic dividing $L$. Equivalently,
\begin{equation}\label{eq:finite-differential}
 |\eta_{jk}|_\xi\le
 |x|^k\min_{i\in\{0,1,t\}}|x-a_i|
 \prod_{i\in\{0,1,t\}}|x-a_i|^{-\alpha_i}.
\end{equation}
When $|t|=|1-t|=1$, at most one of the three distances is less
than one for $|x|\le1$, and its exponent in
\eqref{eq:finite-differential} is positive. For $|x|>1$ all
distances equal $|x|$, and the total exponent is
$k+1-\alpha_0-\alpha_1-\alpha_t\le-1/L$. Hence the form is
integral on every vertical component.

If $|t|=s<1$, inside the disc containing $0,t$ the distance to
$1$ is one. If $|x|<s$ or $|x-t|<s$, the other distance is
$s$; the positive remaining exponent bounds the right side of
\eqref{eq:finite-differential} by $s^{k+1-\alpha_0-\alpha_t}$.
If both distances lie between $s$ and one they are equal, giving
the bound $\max(1,s^{k+1-\alpha_0-\alpha_t})$. Outside this disc
the bound is one. Therefore only $k=0$ needs a factor,
$t^{s_{0j}}$, where
\[
 s_{ij}=(\alpha_i+\alpha_t-1)_+\quad(i=0,1,\infty).
\]
If $|1-t|<1$, use $1-x$ in place of $x$; in a two-dimensional
eigenspace replacing $(1,x)$ by $(1,1-x)$ has determinant $-1$.
The required factor is then $(1-t)^{s_{1j}}$.

Finally, if $|t|>1$, put $Z=1/x$, $U=1/t$ and
$\bar y=yZ^2(-t)^{-\beta_t}$. The transformed weights at
$0,1,U,\infty$ are $\beta_\infty,\beta_1,\beta_t,\beta_0$.
The old $k$th form is the new $(d_j-1-k)$th form multiplied by
$(-t)^{-\alpha_t}$ and a root of unity. Its determinant has
valuation at least $(d_j\alpha_t-s_{\infty j})v(U)$.

The rescaled forms are regular at the generic points of all
vertical divisors and on the generic fiber. The codimension-one
criterion for a line bundle on a regular model therefore makes them
global sections of the relative dualizing sheaf. These sections are
exactly the N\'eron invariant differentials of $J_C$, by
\cite[Proposition 2.4.3]{ErikssonHalleNicaise2014}; its degree-one
divisor hypothesis was arranged above. The cited statement can be
applied after strict henselization at each finite place, so that the
residue field is algebraically closed. N\'eron models and the relative
dualizing sheaf commute with \'etale base change, and the resulting
equality of lattices descends by faithful flatness. Pullback along the extension
of $A\hookrightarrow J_C$ to N\'eron models preserves integrality.
This proves the same lower bound for the wedge on the actual $A$.
Writing
\[
 S_i=\sum_j s_{ij},\qquad D_t=\sum_j d_j\alpha_t,
\]
the total normalized finite contribution to the degree of $\eta$
is at least
\begin{equation}\label{eq:finite-total}
 -S_0\log a-S_1\log b+(D_t-S_\infty)\log c.
\end{equation}
We used pairwise coprimality of $a,b,c$, which follows from their
primitive sum. Every finite prime, including primes dividing $L$,
has been included.

\emph{Archimedean places.}
For the curve Hodge norm $\|\omega\|^2=(i/2)\int_C
\omega\wedge\overline\omega$, projection to the $x$-line gives
\[
 \|\eta_{jk}\|^2=L I_{jk},\qquad
 I_{jk}=\int_{\mathbb C}|x|^{2k-2\alpha_0}|x-1|^{-2\alpha_1}
                         |x-t|^{-2\alpha_t}\,d^2x.
\]
Assume first $t\le1/2$ and put
$\Delta=k+1-\alpha_0-\alpha_t$,
$A_i=(1-\alpha_i)^{-1}$, and
\[
 \delta=\min\bigl(\{\alpha_i,1-\alpha_i:i=0,1,t,\infty\}
           \cup\{\operatorname{dist}(j/n_1,\mathbb Z)\}\bigr).
\]
Because $\beta_0+\beta_t=1+1/n_1$ and $n_1\mid L$, we have
$|\Delta|\ge\delta\ge1/L$. Also $\delta\le1/2$.
Radial integration over four regions gives the following bounds,
after extracting the common factor $\pi t^{-2(-\Delta)_+}$:
\[
\begin{array}{c|c}
 \text{region}&\text{remaining upper bound}\\\hline
 |x|\le3t/2&576+64A_0+64A_t\\
 3t/2\le|x|\le3/4&144/|\Delta|\\
 3/4\le|x|\le2&576A_1\\
 |x|\ge2&16A_\infty
\end{array}
\]
Here are explicit estimates behind the table. In the first region
write $x=tz$; then $|1-x|\ge1/4$. In the discs of radius $1/2$
about $z=0,1$, the nonsingular factors cost at most $64$ and the
radial integrals cost $\pi A_0,\pi A_t$. Outside both discs,
the two remaining factors cost at most $4$ each, $|1-x|^{-2\alpha_1}$
costs at most $16$, and the area is at most $9\pi/4$.
In the second region use $|x-t|\ge|x|/3$ and $|x-1|\ge1/4$,
then integrate $r^{2\Delta-1}$. In the third region the other
two factors cost at most $64$, and the disc $|x-1|\le3$ gives
the factor $9\pi A_1$. In the last region each of $|x-1|$ and
$|x-t|$ is at least $|x|/2$; the decay margin
$\alpha_0+\alpha_1+\alpha_t-k-1=d_j-k-\alpha_\infty$
is at least $1-\alpha_\infty$.
Since $A_i,|\Delta|^{-1}\le\delta^{-1}$ and
$576\le288\delta^{-1}$, summing the table yields
\[
 I_{jk}\le1152\pi\delta^{-1}t^{-2(-\Delta)_+}
          <10^8 L\,t^{-2(-\Delta)_+}.
\]
For $t\ge1/2$ reflect $x\mapsto1-x$ and exchange
$\alpha_0,\alpha_1$. This preserves the wedge up to a unit,
also when $d_j=2$. Hadamard's inequality now bounds the norm of
the wedge for the dual Hermitian metric of $\lambda_A$ by
\begin{equation}\label{eq:curve-wedge-bound}
 (10^4L)^g t^{-S_0}(1-t)^{-S_1}.
\end{equation}
Orthogonality of the primitive projector for the principal
Jacobian polarization ensures that restriction to $A$ preserves
the dual Hermitian metric on these primitive differentials.

\emph{The polarization factor.}
The projector $e_L$ is Rosati self-adjoint, since character order
is unchanged by inversion. The kernel of the restricted
polarization is $A\cap A^\perp$. On $A$, the integral
endomorphism $Le_L$ is multiplication by $L$, whereas on
$A^\perp$ it is zero. Thus this kernel is killed by $L$.
Each elementary divisor of the polarization type divides $L$,
and its volume is consequently
\[
 v(\lambda_A)=\int_Ac_1(\lambda_A)^g/g!\le L^g.
\]
The square of the Faltings norm of a top form is its squared
dual-Hermitian determinant norm multiplied by this volume.
For completeness, in linear coordinates the polarization
Hermitian matrix is $Q$; its volume density contributes
$\det Q$, whereas the determinant norm on cotangent vectors
contributes $(\det Q)^{-1}$. Multiplying by the polarization
volume gives exactly the coordinate top-form integral in our
definition of $\|\cdot\|_F$. Thus
\eqref{eq:curve-wedge-bound} bounds the Faltings norm after a
further factor $L^{g/2}$. Its negative logarithm is at least
\begin{equation}\label{eq:arch-total}
 S_0\log t+S_1\log(1-t)
       -g\bigl(\tfrac32\log L+\log(10^4)\bigr).
\end{equation}

Adding \eqref{eq:finite-total} and \eqref{eq:arch-total} cancels
$\log a$ and $\log b$, leaving
\[
 \kappa=\frac1g\sum_j
 \left(d_j\alpha_t-s_{0j}-s_{1j}-s_{\infty j}\right)
\]
as the coefficient of $H$. To compute it, put $P(x)=x^2-x$.
The identity
\[
 P(\{x+y\})=P(x)+P(y)+2xy-2(x+y-1)_+
\]
and $\beta_i+\beta_t=1+1/n_i$, with the natural matching of
the three fixed branch points, give
\[
 2\left(d_j\alpha_t-\sum_i s_{ij}\right)
 =\sum_{i=1}^3P(\{j/n_i\})-\sum_{i\in\{0,1,t,\infty\}}P(\alpha_i).
\]
For a reduced denominator $h$, averaging $P$ over its unit
residues gives $(b(h)-1)/6$. This follows by M\"obius inversion
from
$\sum_{a=1}^hP(a/h)=-h/6+1/(6h)$.
The projection of unit residues modulo $L$ to those modulo
any divisor $h$ is surjective with equal fibers. Averaging the
last identity therefore proves \eqref{eq:kappa-all} and the
five displayed formulas. Their minima give $\kappa\ge1/48$:
the smallest case is $(3,3,4)$; in the other four cases the
displayed formulas give larger bounds. Finally $L\le2N$ and
$N\ge27$ imply
$\tfrac32\log L+\log(10^4)\le4\log(4N)$.
This proves both assertions in \eqref{eq:uniform-geometric-height}.
\end{proof}

\begin{remark}
The lower bound concerns the primitive subvariety with its actual
restricted polarization. It is not inferred from an unspecified
moduli-height comparison. It does not provide the independent
upper bound on $h_F(A)/g$ needed to bound $H$ for all generalized
Fermat solutions. The curve with $(cx-a)^{m_t}$ in place of
$(x-t)^{m_t}$ is geometrically isomorphic by a scalar change of
$y$; stable Faltings height and the restricted polarization are
preserved by that isomorphism.
\end{remark}

\subsection{A sufficient upper-height condition for finiteness}

The lower bound just proved can be used without any reference to a
particular formula for CM heights. The following consequence records
the exact missing upper-height input.

\begin{corollary}\label{cor:height-reduction}
Fix effective real numbers $A_0,B_0\ge0$. Consider primitive solutions
of \eqref{eq:main-equation}, choose a nondiagonal reduced signature,
and form the actual abelian subvariety $A$ of
Theorem~\ref{thm:uniform-geometric-height}. All such solutions for which
\begin{equation}\label{eq:hF-sufficient-upper}
 \frac{h_F(A)}{\dim A}\le A_0\log(4N)+B_0
\end{equation}
have an effective height bound. More explicitly, put
\[
 D_0=144(A_0+4),\qquad
 E_0=48(A_0+4)\log\left(\frac4{(\log2)^3}\right)+48B_0.
\]
Then
\[
 H\le (D_0+\sqrt{E_0})^2.
\]
The original exponents are consequently at most
$(D_0+\sqrt{E_0})^2/\log2$.
\end{corollary}

\begin{proof}
Since all bases exceed one, each reduced exponent is at most
$H/\log2$ and $N\le(H/\log2)^3$.
Theorem~\ref{thm:uniform-geometric-height} and
\eqref{eq:hF-sufficient-upper} therefore give
$H\le D_0\log H+E_0$. We have $H>1$ for the equations under
consideration. For $H\ge1$, $\log H\le\sqrt H$, so
$H\le D_0\sqrt H+E_0$. Solving this quadratic inequality in
$\sqrt H$ gives the stated, slightly enlarged bound. The last
assertion follows from $x_i\ge2$ for the original representation.
\end{proof}

\begin{remark}
The upper bound in this corollary is a condition on the same polarized
abelian subvariety and the same stable height as in the lower bound.
An upper bound for an isogenous maximal-order CM variety must be
accompanied by the cost of that isogeny before it can be substituted
here. The corollary does not prove that geometric CM implies
\eqref{eq:hF-sufficient-upper} with fixed $A_0,B_0$.
\end{remark}

\begin{proposition}[A weaker sufficient upper-height input]
\label{prop:subpower-height-reduction}
Fix effective $C>0$ and $0<\delta<1/2$, and put
$\alpha=1/2-\delta$. On any class of primitive power triples and
non-diagonal reduced signatures for which the same actual factor $A$
satisfies
\[
 \frac{h_F(A)}{\dim A}\le C N^\alpha,
\]
the height is effectively bounded. More explicitly, put
\[
 B=48C+192\left(\log4+\frac1{e\alpha}\right),\qquad
 Q=\left[C_2B^2\left(\log2+\frac1{e\delta}\right)\right]^{1/\delta},
\]
where $C_2=24(16e)^8/(\log2)^2$ is the constant in
Lemma~\ref{lem:sa-two-logs}. Then $N<Q$ and $H<BQ^\alpha$.
Every original exponent is at most $BQ^\alpha/\log2$.
\end{proposition}

\begin{proof}
The geometric lower bound gives
$H\le48CN^\alpha+192\log(4N)$. For $N\ge1$,
$\log N\le N^\alpha/(e\alpha)$, so $H\le BN^\alpha$.
Lemma~\ref{lem:sa-two-logs}, applied to the reduced representation,
gives $N<C_2H^2\log(2N)$. Hence
\[
 N^{2\delta}<C_2B^2\log(2N)
 \le C_2B^2\left(\log2+\frac1{e\delta}\right)N^\delta.
\]
This bounds $N$ by $Q$ and then $H$ by $BQ^\alpha$.
The original-exponent assertion uses the unchanged power values
and the fact that each original base is at least two.
\end{proof}

\section{Effective bounds with varying prime support}
\label{sec:varying-support}

The results in this section are consequences of published estimates for
linear forms in logarithms and of the effective inequality of Stewart and
Yu.  Their purpose is to make the dependence on independently varying
exponents and on the actual prime support explicit.  They do not assert
that every primitive solution satisfies one of the support conditions.

Let
\[
 a_i=x_i^{n_i}>1\quad (i=1,2,3),\qquad a_1+a_2=a_3,
 \qquad \gcd(a_1,a_2)=1,
 \qquad n_i\geq3.
\]
Put
\[
 \begin{gathered}
 H=\log a_3,\quad N=n_1n_2n_3,\quad L=\log(2N),\\
 R=\operatorname{rad}(a_1a_2a_3),\quad
 I=\gcd\bigl(R,\operatorname{rad}(2N)\bigr),\quad W=R/I.
 \end{gathered}
\]
In particular, $W$ is the product of the primes dividing $a_1a_2a_3$
which do not divide $2N$.  We always have $I\leq2N$.  No primality or
distinctness assumption on the $n_i$ is imposed in this subsection.

\begin{lemma}[Two logarithms at a specified prime]
\label{lem:sa-two-logs}
Let $X,Y,Z>1$ be pairwise coprime integers and let $r,s,k\geq3$.
Suppose that one of $X^r,Y^s,Z^k$ is the sum of the other two.
For every prime $P\mid Z$,
\begin{equation}\label{eq:sa-local}
 k v_P(Z)<C_0\frac{P}{(\log P)^2}\log X\log Y
              \log\bigl(2\max(r,s)\bigr),
 \qquad C_0=12(16e)^8.
\end{equation}
Consequently, if $x_k$ is the unique even base in the initial notation,
then
\begin{equation}\label{eq:sa-product}
 N v_2(x_k)<C_2H^2L,
 \qquad C_2=\frac{2C_0}{(\log2)^2}.
\end{equation}
\end{lemma}

\begin{proof}
Apply Proposition~3.12 of \cite{BBGMOS2025}, with the numbering of
arXiv:2310.09704v1, over $\mathbb Q$ to
\[
 \Lambda=X^{2r}Y^{-2s}-1
 =\frac{(X^r-Y^s)(X^r+Y^s)}{Y^{2s}}.
\]
The two bases are nonzero, $\Lambda\ne0$, and the exponent parameter is
$B=2\max(r,s)$.  Pairwise coprimality and $X,Y>1$ imply
$X^r\ne Y^s$.  The height factor is $\log X\log Y$, since the height
cutoff in degree one is $\log2$.  With the normalization
$|z|_P=P^{-v_P(z)}$, the cited proposition gives
\[
 v_P(\Lambda)<C_0\frac{P}{(\log P)^2}
                       \log X\log Y\log B.
\]
Since $P\nmid XY$, the denominator of $\Lambda$ is a $P$-adic unit.
One of its numerator factors has absolute value $Z^k$, for either
position of $Z^k$ in the equation.  Thus
$v_P(\Lambda)\geq k v_P(Z)$, proving \eqref{eq:sa-local}.

There is exactly one even term in a primitive positive sum.  Apply
\eqref{eq:sa-local} at $P=2$ to this term, multiply by the other two
exponents, and use $n_i\log x_i\leq H$ and
$\log(2\max_i n_i)\leq L$.  This proves \eqref{eq:sa-product}.
The squaring of the ratio is what permits the same argument for the sum
and difference positions, including repeated and even exponents.
\end{proof}

Choose an effective absolute constant $C_S\geq1$ such that the theorem
of Stewart and Yu \cite[Theorem~1]{StewartYu2001} implies
\begin{equation}\label{eq:sa-SY}
 H\leq C_S R^{1/3}\bigl(\log(2R)\bigr)^3.
\end{equation}
The numerical value of $C_S$ is not optimized here.

\begin{theorem}[A uniform radical lower bound]
\label{thm:sa-radical}
There is an effective absolute $c_R>0$ such that
\begin{equation}\label{eq:sa-radical}
 R\geq c_R\frac{N^{3/2}}{L^{21/2}},
 \qquad
 W\geq \frac{c_R}{2}\frac{N^{1/2}}{L^{21/2}}.
\end{equation}
One may take
\[
 c_R=\min\left\{1,C_2^{-3/2}(27C_S)^{-3}\right\}.
\]
More generally, suppose $1\leq U\leq N$ and $H\geq c_1U$ for an
effective $c_1>0$.  Then
\begin{equation}\label{eq:sa-U}
 R\geq \min\left\{1,\left(\frac{c_1}{27C_S}\right)^3\right\}
                  \frac{U^3}{L^9}.
\end{equation}
\end{theorem}

\begin{proof}
If $R\geq N^3$, both asserted lower bounds for $R$ follow directly
from $L>1$ and $U\leq N$.  Otherwise
$\log(2R)\leq3L$, and \eqref{eq:sa-SY} gives
$H\leq27C_S R^{1/3}L^3$.  Combining this with
$N<C_2H^2L$ proves the first inequality in \eqref{eq:sa-radical}.
The second follows from $I\leq2N$.  Combining the same height upper
bound with $H\geq c_1U$ proves \eqref{eq:sa-U}.
\end{proof}

\begin{corollary}[Effective finite support ranges]
\label{cor:sa-finite}
Fix effective real numbers $T\geq1$ and $0<\eta<1/2$.
There is an effectively computable $B(T,\eta)$ such that all solutions
satisfying
\begin{equation}\label{eq:sa-power-window}
 W\leq T N^{1/2-\eta}
\end{equation}
have $H\leq B(T,\eta)$.  The same conclusion holds under either
$R\leq T N^{3/2-\eta}$ or, for fixed effective $\delta>0$,
\begin{equation}\label{eq:sa-log-window}
 W\leq \frac{T N^{1/2}}{L^{21/2+\delta}}.
\end{equation}
The bounds are uniform in all bases and exponents and in the prime
support.  In particular they apply to the three reduced signature
shapes $(p,q,r)$, $(4,p,q)$, and $(p,p,q)$.
\end{corollary}

\begin{proof}
Under \eqref{eq:sa-power-window}, Theorem~\ref{thm:sa-radical} yields
\[
 N^\eta\leq\frac{2T}{c_R}L^{21/2}.
\]
For example, $\log x\leq x^a/(ea)$ for $x\geq1$, $a>0$, gives
\[
 L\leq\left(\log2+\frac{21}{e\eta}\right)N^{\eta/21}.
\]
Thus an admissible bound for $N$ is
\begin{equation}\label{eq:sa-N-explicit}
 N\leq\left[
  \frac{2T}{c_R}
  \left(\log2+\frac{21}{e\eta}\right)^{21/2}
 \right]^{2/\eta}.
\end{equation}
The support condition then bounds $R\leq2TN^{3/2-\eta}$, and
\eqref{eq:sa-SY} bounds $H$.  The condition on $R$ is treated directly
in the same way.  Finally, \eqref{eq:sa-log-window} implies
$L^\delta\leq2T/c_R$, after which $N,R,H$ are successively bounded.
Every original exponent in a representation with base greater than
one is at most $H/\log2$, even if reduced exponents were used to define
$N$.  Integer enumeration below the resulting height bound is therefore
finite and effective.
\end{proof}

\begin{remark}
Keeping the actual internal support $I$ can materially enlarge the
admissible range.  For instance, if $I\leq C N^\beta$ with fixed
effective $C$ and $\beta$, the condition
$W\leq T N^{3/2-\beta-\eta}$ suffices.  The logarithmic range
\eqref{eq:sa-log-window} is asymptotically wider than every fixed power
saving \eqref{eq:sa-power-window}.  None of these observations gives a
practical search bound without a numerical assessment of the constants.
\end{remark}

\subsection{Repeated odd exponents and the position of the even term}

We first record the effective fixed-prime estimate needed below.

\begin{lemma}\label{lem:sa-fixed2}
For every effective $\epsilon>0$ there is an effective $C_\epsilon$
such that every primitive positive sum $a+b=c$ satisfies
\[
 v_2(abc)\leq C_\epsilon\operatorname{rad}(abc)^\epsilon.
\]
\end{lemma}

\begin{proof}
The assertion is recorded in \cite[Lemma~15.2]{Pasten2018}.
For completeness, its effectivity follows directly from
\cite[Lemmas~1 and~4]{StewartYu2001}.  Let $u,v$ be the two odd terms
and apply Lemma~1 at $2$ to $(u/v)^2-1$, using as generators the
distinct primes dividing $uv$.  Lemma~4 supplies the required Kummer
independence over $\mathbb Q(\zeta_3)$; the prime above $2$ is
unramified.  With $H=\log c$ this gives, for an effective absolute $C$,
\[
 v_2(abc)\ll\log(2H)
               \prod_{\ell\mid uv}(C\log\ell).
\]
The valuation lower bound again holds in both sign positions.  For
any fixed $\epsilon>0$, the factors belonging to sufficiently large
primes satisfy $C\log\ell\leq\ell^{\epsilon/2}$.  There are only
finitely many smaller primes, whose factors can be absorbed into an
effectively computable constant.  Estimate \eqref{eq:sa-SY} also gives
$\log(2H)\ll_\epsilon R^{\epsilon/2}$.  These two estimates prove
the lemma.  The cases with only one generator can equally be treated
by Lemma~2 of Stewart--Yu (or by inserting a fixed extra generator
with exponent zero).
\end{proof}

Let $p,q$ be distinct odd primes.  A primitive solution of signature
$(p,p,q)$ can be written
\begin{equation}\label{eq:sa-repeated}
 x^p-y^p=z^q>0,
 \qquad x,z>1,\quad |y|>1,\quad \gcd(x,y)=1.
\end{equation}
Here $y<0$ represents the sum of the two $p$th powers, whereas
$x>y>1$ represents their difference.  We keep
$H=\log\max(x^p,|y|^p,z^q)$ and now put $N=p^2q$.

\begin{proposition}[The linear factor]
\label{prop:sa-linear-factor}
Put $D=x-y$ and suppose $D>1$.  Then
\begin{equation}\label{eq:sa-D-shape}
 D=d^q/p^\iota,
 \quad d\mid z,\quad d>1,
 \quad\iota=\begin{cases}1,&p\mid D,\\0,&p\nmid D.\end{cases}
\end{equation}
There is an effective absolute $c>0$ such that
\begin{equation}\label{eq:sa-repeat-bound}
 W\geq c\frac{(pq)^2}{\bigl(\log(2p^2q)\bigr)^9}.
\end{equation}
\end{proposition}

\begin{proof}
Let $F=(x^p-y^p)/(x-y)$.  Since $x,y$ are coprime,
$\gcd(D,F)$ divides $p$.  Moreover, $p\mid F$ precisely when
$p\mid D$, and in that case $v_p(F)=1$ by the elementary lifting
formula for $x^p-y^p$.  Comparing valuations in $DF=z^q$ proves
\eqref{eq:sa-D-shape}.  If $\iota=1$ then $p\mid d$, so in both
cases $\log D\geq(q-1)\log d$.  On the other hand
$D\leq2\max(x,|y|)\leq2e^{H/p}$, and consequently
\[
 H\geq p\bigl((q-1)\log d-\log2\bigr)
       \geq \frac{pq}{3}\log d
       \geq\frac{\log2}{3}pq.
\]
Use \eqref{eq:sa-U} with $U=pq$ and $I\leq2pq$.
\end{proof}

\begin{proposition}[Odd exponent on the even term]
\label{prop:sa-odd-even}
Suppose the reduced signature is $(p,p,q)$ or $(4,p,q)$, where
$p,q$ are distinct odd primes, and the even term has exponent $p$.
For every effective $\gamma>0$ there is an effective $c_\gamma>0$
such that
\begin{equation}\label{eq:sa-near-square}
 W\geq c_\gamma N^{2-\gamma}.
\end{equation}
Consequently, for fixed effective $T\geq1$ and $\eta>0$, the
condition $W\leq TN^{2-\eta}$ bounds the height effectively.
\end{proposition}

\begin{proof}
Always $H\geq q\log2$.  Thus \eqref{eq:sa-U} and $I\leq2pq$
give
\[
 W\gg\frac{q^2}{pL^9}\gg\frac{N^2}{p^5L^9}.
\]
The second estimate is exact up to an absolute factor: for
$N=p^2q$ it is an equality before the logarithmic factor; for
$N=4pq$, $q^2/p=N^2/(16p^3)\geq N^2/(16p^5)$.
If $W\geq N^2$, there is nothing to prove.  Otherwise
$R=IW\leq2N^3$.  Since the even term has exponent $p$,
Lemma~\ref{lem:sa-fixed2} gives $p\ll_\epsilon N^{3\epsilon}$.
Taking $\epsilon=\gamma/30$ and using
$L^9\ll_\gamma N^{\gamma/2}$ proves
\eqref{eq:sa-near-square}.  Compare this with the stated upper bound
for $W$, taking $\gamma=\eta/2$, to bound $N$.  The bounds on $R$
and $H$ then follow as before.
\end{proof}

\begin{corollary}\label{cor:sa-all-repeated}
For the entire signature $(p,p,q)$ and fixed effective $T\geq1$,
$\eta>0$, the condition $W\leq TN^{1-\eta}$ gives an effective
uniform height bound.
\end{corollary}

\begin{proof}
If the even term is $z^q$, both $x$ and $y$ are odd, so $D>1$.
Proposition~\ref{prop:sa-linear-factor} gives
$W\gg(pq)^2/L^9=Nq/L^9\geq N/L^9$, which bounds $N$ under the
stated hypothesis.  If a $p$th power is the even term, use
Proposition~\ref{prop:sa-odd-even}.  This also includes the adjacent
root case $x-y=1$, which was excluded from
Proposition~\ref{prop:sa-linear-factor}.
\end{proof}

\subsection{Bounding support after removing the cyclotomic factor}

\begin{theorem}\label{thm:sa-partner-radical}
In \eqref{eq:sa-repeated}, suppose $D=x-y>1$ and put
$R'=\operatorname{rad}(|xyD|)$.  For any fixed effective $T\geq1$
and $\eta>0$, the condition
\[
 R'\leq Tq^{3-\eta}
\]
gives an effective uniform bound for $H,p,q,x,|y|,z$.
No restriction on the primes dividing the cyclotomic factor
$(x^p-y^p)/(x-y)$ is required.
\end{theorem}

\begin{proof}
The three absolute values associated with $x,y,D$ can be reordered
to form a primitive positive sum.  Write $M'$ for their maximum.
From \eqref{eq:sa-D-shape},
$\log M'\geq\log D\geq(q-1)\log2$.
Stewart--Yu applied to this smaller triple gives
\[
 (q-1)\log2\leq C_S(R')^{1/3}\bigl(\log(2R')\bigr)^3.
\]
The assumed condition therefore yields
$q^{\eta/3}\ll_T(\log(2Tq^3))^3$, and bounds $q$ effectively.
It then bounds $R'$ and $M'$, hence $x$ and $|y|$.

The remaining exponent $p$ must still be bounded; a bound on
$x,y,q$ alone is not the end of the argument.  Write $p=qk+r$ with
$0\leq r<q$.  The original equation becomes
\[
 f\bigl((x/y)^k\bigr)=(z/y^k)^q,
 \qquad f(T)=x^rT^q-y^r.
\]
Let $S$ consist of the archimedean place of $\mathbb Q$ and the
primes dividing $y$.  Both arguments are $S$-integers, and $f$ has
$q\geq3$ distinct roots.  Proposition~4.3 of \cite{BBGMOS2025}
therefore provides an effective bound for
$h((x/y)^k)=k\log\max(x,|y|)$.
For an explicit specialization, if $s=1+\omega(|y|)$ and
$Q_S=\operatorname{rad}(|y|)$, its upper bound is
\[
 (6qs)^{14q^6s}\max(1,x^r,|y|^r)^{8q^5}Q_S^{3q^4}.
\]
All parameters other than $k$ already range over effective finite
sets.  Taking the maximum of this expression over those sets bounds
$k,p$, and then $z$ and $H$.
\end{proof}

\subsection{A fully explicit local test}

The next consequence is useful when a candidate is specified by its
bases and a prime divisor, because it does not require a numerical
version of $C_S$.

\begin{proposition}\label{prop:sa-explicit-test}
In Lemma~\ref{lem:sa-two-logs}, assume $k\geq\max(r,s)$.
Fix effective rational numbers $T\geq1$ and $0<\delta\leq1$.
If some prime $P\mid Z$ satisfies
\[
 \frac{P}{(\log P)^2}\log X\log Y\leq Tk^{1-\delta},
\]
put
\[
 C_*=12\cdot48^8,\qquad
 K=\max\left(3,
  \left\lceil C_*T(1+2/\delta)\right\rceil^{\lceil2/\delta\rceil}
 \right).
\]
Then $k<K$ and
\[
 \max(X^r,Y^s,Z^k)<2^{1+4\lceil T\rceil K^2}.
\]
\end{proposition}

\begin{proof}
Lemma~\ref{lem:sa-two-logs} implies
$k^\delta<C_0T\log(2k)$.  Since
$\log(2k)\leq(1+2/\delta)k^{\delta/2}$ and $C_0<C_*$,
the stated integer bound for $k$ follows.  The minimum of
$t/(\log t)^2$ for $t>1$ is $e^2/4>1$ and
$\log X,\log Y\geq\log2>1/2$.  The hypothesis thus gives
$\log X,\log Y<2Tk^{1-\delta}$.  Finally,
$\max(X^r,Y^s,Z^k)\leq2\max(X^r,Y^s)$, so its logarithm is less
than $\log2+2TK^{2-\delta}$, which is below the displayed
integer-power bound.
\end{proof}

\section{Simultaneous constraints on multiplicity groups}
\label{sec:multiplicity-groups}

The preceding support estimates use a fixed number of logarithms.
Here we combine a variable number of logarithms with the global product
of valuations theorem of Pasten.  The separation of large and small
multiplicities follows the method of \cite{Pasten2023}.  We retain the
three outer exponents, integrate over all multiplicity thresholds, and
combine the constraints arising from the three positions of the sum.
This gives explicit leading constants and restrictions on any sequence
approaching the lower bound.  These are asymptotic restrictions, not an
effective upper bound for unrestricted solutions.

As before, let
\[
 a_i=x_i^{n_i}>1,\qquad a_1+a_2=a_3,\qquad
 \gcd(a_1,a_2)=1,\qquad n_i\geq3.
\]
In this section put
\[
 \begin{gathered}
 m=\min_i n_i,\quad R=\operatorname{rad}(x_1x_2x_3),\quad H=\log a_3,\\
 \mathcal L=\log R,\qquad s=\log m,\qquad b=\log s.
 \end{gathered}
\]
Thus $R\geq30$, $s>1$, and $b>0$.
For each position define
\[
 A_i=\log\max_{\ell\mid x_i}\frac{v_\ell(a_i)}{\ell}.
\]
The values $A_i$ need not be positive.  If $\ell_i$ denotes the least
prime divisor of $x_i$, then $A_i\geq\log n_i-\log\ell_i$.

Group the prime factors of each base according to their multiplicity:
\[
 G_{i,j}=\prod_{\substack{\ell\mid x_i\\v_\ell(x_i)=j}}\ell,
 \qquad x_i=\prod_{j\geq1}G_{i,j}^{\,j}.
\]
Empty groups are omitted.  Write $d_i$ for the number of nonempty
groups, and let
\[
 k_i(u)=\#\{j:G_{i,j}>1,\ \log j>u\}\quad(u\geq0).
\]
All the integers $G_{i,j}$, across the three positions, are pairwise
coprime and squarefree.

\begin{theorem}[An integrated three-position inequality]
\label{thm:ma-integrated}
There is an absolute constant $C>0$ with the following property.
For every $\epsilon>0$ there is a constant $D_\epsilon\geq0$, depending
only on $\epsilon$, such that, on putting
\[
 E=C\left(\log(2\mathcal L)+\frac{\mathcal L}{s}\right),
 \qquad T_i=(A_i-E)_+,
\]
and ordering $T_{(1)}\geq T_{(2)}\geq T_{(3)}$, we have
\begin{equation}\label{eq:ma-integrated}
 \left((8/3+\epsilon)\mathcal L+D_\epsilon\right)b
 \geq sT_{(1)}+\frac{T_{(1)}^2}{4}
       +\frac{s\Delta}{2}+\frac{\Delta^2}{8},
 \qquad
 \Delta=(T_{(2)}+T_{(3)}-T_{(1)})_+.
\end{equation}
The constant $C$ is independent of $\epsilon$, of the bases, and of
the exponents.  Also, for each permutation $\{i,j,k\}=\{1,2,3\}$,
the left side of \eqref{eq:ma-integrated} is at least
\begin{equation}\label{eq:ma-weighted}
 \min(\log n_j,\log n_k)T_i+\frac{T_i^2}{4}.
\end{equation}
\end{theorem}

\begin{proof}
Pasten's theorem \cite[Theorem~1.10]{Pasten2018}, also stated as
\cite[Theorem~2.5]{Pasten2023}, gives
\begin{equation}\label{eq:ma-product}
 \prod_{\ell\mid R}v_\ell(a_1a_2a_3)
 \leq K_\epsilon R^{8/3+\epsilon}.
\end{equation}
From each nonempty group $G_{i,j}$ select one prime.  Its valuation
in $a_1a_2a_3$ is $n_i j$.  Selected primes are distinct, and all
unselected valuations are at least one.  Taking logarithms in
\eqref{eq:ma-product}, and increasing $K_\epsilon$ to be at least one,
therefore yields
\begin{equation}\label{eq:ma-budget}
 \sum_{i=1}^3\left((\log n_i)d_i+
                   \int_0^\infty k_i(u)\,du\right)
 \leq(8/3+\epsilon)\mathcal L+D_\epsilon,
 \qquad D_\epsilon=\log K_\epsilon.
\end{equation}

We next obtain lower bounds for the group counts.  For $i=1,2,3$
respectively choose
\[
 \xi_i=a_2/a_3,\qquad a_1/a_3,\qquad -a_1/a_2.
\]
If $\ell\mid x_i$, then the denominator is an $\ell$-adic unit and
\[
 -\log|1-\xi_i|_\ell=v_\ell(a_i)\log\ell,
 \qquad h(\xi_i)\leq H.
\]
Let $g_1,\ldots,g_n>1$ be multiplicatively independent rational
integers whose generated group, together with $-1$, contains $\xi_i$.
The Evertse--Gy\H{o}ry approximation estimate, in the form
\cite[Theorem~2.1(ii)]{Pasten2023}, gives an absolute $K>1$ such that
\begin{equation}\label{eq:ma-approx}
 v_\ell(a_i)\log\ell
 \leq K^n\frac{\ell}{\log\ell}
        \log\max(e,\ell H)\prod_{a=1}^n h(g_a).
\end{equation}
The effective bound of Stewart--Yu
\cite[Theorem~1]{StewartYu2001} implies
$1+\log H\ll\mathcal L$ with an absolute constant.
Since $\log\ell\leq\mathcal L$ and $\log\ell\geq\log2$,
division by $\ell\log\ell$ and then taking logarithms show that
\begin{equation}\label{eq:ma-A}
 A_i\leq C_1\log(2\mathcal L)+
                     \log\left(K^n\prod_{a=1}^nh(g_a)\right)
\end{equation}
for an absolute $C_1$.

Fix $\{i,j,k\}=\{1,2,3\}$.  First use all the groups $G_{j,v}$ and
$G_{k,v}$ separately as generators.  Their logarithmic heights sum to
at most $\mathcal L$.  The arithmetic--geometric mean inequality gives
\begin{equation}\label{eq:ma-count0}
 A_i\leq C_1\log(2\mathcal L)
       +(d_j+d_k)\log\frac{K\mathcal L}{d_j+d_k}.
\end{equation}
Next fix $u\geq0$.  Within each of the two bases separately, replace
all groups with $\log v\leq u$ by the single integer
$\prod_{\log v\leq u}G_{j,v}^{v}$ or
$\prod_{\log v\leq u}G_{k,v}^{v}$, omitting it if it is one.
Each of these at most two generators has height at most
$e^u\mathcal L$.  Keep the remaining groups individually.
The resulting generators still have disjoint prime supports and
generate a group containing $\xi_i$: the separate merging preserves
the ability to use the distinct outer exponents $n_j,n_k$.
If $n'=k_j(u)+k_k(u)$, their unmerged heights sum to at most
$\mathcal L$.  Thus \eqref{eq:ma-A} now gives
\begin{equation}\label{eq:ma-countu}
 A_i\leq2u+C_2'\log(2\mathcal L)
              +n'\log\frac{K\mathcal L}{n'},
\end{equation}
where the last term is zero when $n'=0$.

For every $t>0$,
\[
 t\log\frac{K\mathcal L}{t}
 =tb+t\log\frac{K\mathcal L}{st}
 \leq tb+\frac{K\mathcal L}{es}.
\]
Choose the absolute constant $C$ in the statement large enough to
absorb the error terms in \eqref{eq:ma-count0} and
\eqref{eq:ma-countu}.  Then, simultaneously for all positions and
all $u\geq0$,
\begin{equation}\label{eq:ma-pairs}
 b(d_j+d_k)\geq T_i,
 \qquad b(k_j(u)+k_k(u))\geq(T_i-2u)_+.
\end{equation}

For three nonnegative variables with lower bounds on their pairwise
sums, their total is at least the maximum of the largest pairwise
lower bound and half the sum of all three lower bounds.  Therefore
\[
 b\sum_i d_i\geq T_{(1)}+\Delta/2.
\]
At each level $u$, put $V_i=(T_{(i)}-2u)_+$.  The same observation
gives
\[
 b\sum_i k_i(u)
 \geq\max\{V_1,(V_1+V_2+V_3)/2\}
 =V_1+\tfrac12(\Delta-2u)_+.
\]
To verify the last equality, if $u<T_{(3)}/2$ then
$V_2+V_3-V_1=T_{(2)}+T_{(3)}-T_{(1)}-2u$.
If $u\geq T_{(3)}/2$, then $V_3=0$ and $V_2\leq V_1$.
Also $0\leq\Delta\leq T_{(3)}$, so the same formula applies in
both intervals.
Integration yields
\[
 b\sum_i\int_0^\infty k_i(u)\,du
 \geq T_{(1)}^2/4+\Delta^2/8.
\]
Since $\log n_i\geq s$, combining the last two inequalities with
\eqref{eq:ma-budget} proves \eqref{eq:ma-integrated}.
For \eqref{eq:ma-weighted}, retain just the pair $j,k$ in
\eqref{eq:ma-budget} and use \eqref{eq:ma-pairs}; its weighted
group count is at least
\[
 \min(\log n_j,\log n_k)T_i/b,
\]
and its integrated count is at least $T_i^2/(4b)$.
\end{proof}

\begin{theorem}[Independent thresholds and two simultaneous budgets]
\label{thm:ma-joint}
Retain the notation above, increasing the absolute constant in $E$ if
necessary, and put
\[
 \tau_i=\inf_{u\geq0}\{u+b\,k_i(u)\},\qquad s_i=\log n_i.
\]
Then $\tau_i\geq0$ and, for every $\{i,j,k\}=\{1,2,3\}$,
\begin{equation}\label{eq:ma-tau-pairs}
 A_i\leq E+\tau_j+\tau_k.
\end{equation}
Moreover
\begin{align}
 b\left((8/3+\epsilon)\mathcal L+D_\epsilon\right)
 &\geq \sum_{i=1}^3\left(s_i\tau_i+\frac{\tau_i^2}{2}\right),
 \label{eq:ma-joint-product}\\
 b\mathcal L
 &\geq\sum_{i=1}^3\int_0^{\tau_i}
           (s_i-E-\tau_j-\tau_k+u)_+\,du.
 \label{eq:ma-joint-primes}
\end{align}
If the even position is denoted by $e$, the sum of the other two
$\tau_i$ is at least $s_e-\log2-E$.
In the integrand for position $i$ in \eqref{eq:ma-joint-primes},
one may replace the positive part by
$\max\{\log\ell_i,s_i-E-\tau_j-\tau_k+u\}$, where $\ell_i$ is the
least prime divisor of $x_i$.
\end{theorem}

\begin{proof}
Repeat the grouping argument leading to \eqref{eq:ma-countu}, but
choose independent thresholds $u_j,u_k$ for the two bases.
The merged generators have heights at most
$e^{u_j}\mathcal L,e^{u_k}\mathcal L$, while the
$n'=k_j(u_j)+k_k(u_k)$ unmerged heights have sum at most
$\mathcal L$.  Thus
\[
 A_i\leq C_3\log(2\mathcal L)+u_j+u_k
                         +n'\log(K\mathcal L/n')
 \leq E+(u_j+bk_j(u_j))+(u_k+bk_k(u_k)).
\]
Take the two infima independently to obtain
\eqref{eq:ma-tau-pairs}.  The even-position assertion follows from
$A_e\geq s_e-\log2$.

Let
\[
 w_i=\omega(x_i),\qquad
 K_i(u)=\#\{\ell\mid x_i:\log v_\ell(x_i)>u\}.
\]
Each nonempty multiplicity group contains a prime, so
$K_i(u)\geq k_i(u)$ and $w_i\geq d_i$.
The definition of $\tau_i$ gives
\[
 bw_i\geq bd_i\geq\tau_i,\qquad
 bK_i(u)\geq bk_i(u)\geq(\tau_i-u)_+.
\]
The first inequality for $d_i$ follows by evaluating the infimum at
$u=0$, since $k_i(0)\leq d_i$.
The exact valuation budget is
\[
 B:=\sum_{\ell\mid R}\log v_\ell(a_1a_2a_3)
 =\sum_i\left(s_iw_i+\int_0^\infty K_i(u)\,du\right).
\]
Combining its lower bound with \eqref{eq:ma-product} proves
\eqref{eq:ma-joint-product}.

For each $\ell\mid x_i$, \eqref{eq:ma-tau-pairs} implies
\[
 \log\ell\geq
       (s_i-E-\tau_j-\tau_k+\log v_\ell(x_i))_+.
\]
If $f$ is a nonnegative, nondecreasing, continuous piecewise linear
function on $[0,\infty)$, layer integration gives
\[
 \sum_{\ell\mid x_i}f(\log v_\ell(x_i))
 =w_i f(0)+\int_0^\infty f'(u)K_i(u)\,du
 \geq\frac1b\int_0^{\tau_i}f(u)\,du.
\]
Here the last step is integration by parts after inserting the
two lower bounds for $w_i,K_i$.  Apply this identity to
$f(u)=(s_i-E-\tau_j-\tau_k+u)_+$ and sum over $i$.
This proves \eqref{eq:ma-joint-primes}; using the least-prime
lower bound inside $f$ proves the strengthened version.
\end{proof}

\begin{lemma}[The joint extremal problem]
\label{lem:ma-extremal}
For $t_1,t_2,t_3\geq0$ with $t_2+t_3\geq1$, write $T=t_1+t_2+t_3$
and define
\[
 P(t)=\frac38\left(T+\frac12\sum_i t_i^2\right),\qquad
 F(t)=\sum_i\int_0^{t_i}(1-T+t_i+u)_+\,du .
\]
Then
\[
 \min_{t_2+t_3\geq1}\max\{P(t),F(t)\}=\Gamma,\qquad
 \Gamma=\frac{15}{32}+\frac{3x_*}{8}+\frac{3x_*^2}{16},
 \quad x_*=\frac{22-\sqrt{394}}{10}.
\]
The unique minimizer is $(x_*,1/2,1/2)$ and
$\Gamma=0.5580680110\ldots$.
\end{lemma}

\begin{proof}
Put $x=t_1$ and $a=t_2+t_3$.  At fixed $x,a$, both functions are
minimized by $t_2=t_3=a/2$.
For $P$ this is strict convexity of the sum of squares.
For $F$, with $T$ fixed, its summand is
\[
 \int_1^2 t_i(1-T+v t_i)_+\,dv.
\]
For each $v$ the integrand is the maximum of zero and a convex
quadratic on $t_i\geq0$, and is therefore convex.

At $a=1$ and $0\leq x\leq1/4$,
\[
 P(x,1/2,1/2)=15/32+3x/8+3x^2/16,\qquad
 F(x,1/2,1/2)=3/4-x+x^2/2 .
\]
These functions are respectively strictly increasing and strictly
decreasing, and their unique intersection in this interval is $x_*$.
It remains to verify that no other region decreases the value.
Since $\Gamma<P(1/4,1/2,1/2)=147/256$, any point improving on
$\Gamma$ must satisfy $P<147/256$.  As $a\geq1$, this forces
$x<1/4$ and $T<41/32$.
At the symmetric point it follows that $1-x-a/2>0$, and
\[
 F(x,a/2,a/2)
 =a(1-x)-a^2/4+(x-a+1)_+^2/2 .
\]
As $a$ decreases to $1$ this expression decreases strictly: its
derivative with respect to $a$ is either $1-x-a/2>0$ or
$a/2-2x>0$.  The function $P$ also increases strictly with $a$.
Thus the minimum lies at $a=1$, where the asserted intersection
gives the value.  At a minimizer, $a=1$, $x=x_*$, and strict
convexity of $P$ forces $t_2=t_3=1/2$.
\end{proof}

\begin{corollary}[A joint lower bound depending on the least exponent]
\label{cor:ma-15}
For every $\eta>0$ there exists $m_\eta$ such that all primitive
solutions with $m\geq m_\eta$ satisfy
\[
 \log R\geq(\Gamma-\eta)\frac{(\log m)^2}{\log\log m}.
\]
No numerical value of $m_\eta$ is asserted here.
\end{corollary}

\begin{proof}
Consider any sequence of hypothetical solutions with $m\to\infty$.
It suffices to treat a subsequence on which
$\mathcal L b/s^2$ tends to a finite value $C_*$.  There $E=o(s)$,
and \eqref{eq:ma-joint-product} shows that the $\tau_i/s$ are bounded.
Take a further subsequence on which $\tau_i/s\to t_i$ and, for
this argument only, relabel the even position as $1$.
Then \eqref{eq:ma-tau-pairs} gives $t_2+t_3\geq1$.
In \eqref{eq:ma-joint-product} and \eqref{eq:ma-joint-primes}
use $s_i\geq s$, divide by $s^2$, pass to the limit, and then
let $\epsilon\downarrow0$.  The result is
$C_*\geq\max\{P(t),F(t)\}$.
Lemma~\ref{lem:ma-extremal} gives $C_*\geq\Gamma$.
\end{proof}

\begin{corollary}[Few multiplicity groups in one base]
\label{cor:ma-few-groups}
Consider a sequence of primitive solutions with $m\to\infty$,
and relabel the even position as $1$.
If $d_1=o(s/b)$, then
\[
 \liminf\frac{\mathcal L b}{s^2}\geq\frac34.
\]
If either odd base has $d_i=o(s/b)$, then the lower bound is
\[
 \Gamma_{\mathrm{odd}}
 =\frac9{16}+\frac{3y_*}{8}+\frac{3y_*^2}{16}
 =1.0122408040\ldots,\qquad
 y_*=\frac{11-\sqrt{46}}5 .
\]
If both odd bases have $d_i=o(s/b)$, the normalized radical tends
to infinity.
\end{corollary}

\begin{proof}
Use the limiting problem in the preceding proof.
Since $\tau_i\leq bd_i$, the indicated coordinate $t_i$ is zero.
If $t_1=0$, symmetrization gives, for $a=t_2+t_3\in[1,2]$,
$F=a-a^2/4\geq3/4$; for $a\geq2$, $P\geq9/8$.
If $t_2=0$, put $x=t_1$ and $z=t_3\geq1$.
For $x\geq1$ one has $P\geq9/8$.
For $0\leq x<1$,
\[
 F=z(1-x)+z^2/2+(x-z+1)_+^2/2 .
\]
Its derivative with respect to $z$ is either $1-x+z$ or
$2(z-x)$, both positive.  The same is true of $P$, so the
minimum occurs at $z=1$.  There the increasing function
$P=9/16+3x/8+3x^2/16$ meets the decreasing function
$F=3/2-x+x^2/2$ at $x=y_*$.  This gives the stated value.
If both odd coordinates vanish, the constraint $t_2+t_3\geq1$
is impossible, so no subsequence with bounded normalized radical
exists.
\end{proof}

\begin{corollary}[Two small primes in the odd bases]
\label{cor:ma-45}
Fix $0<\delta<1/2$ and consider a sequence of primitive solutions
with $m\to\infty$ in which each odd base has a prime factor at most
$m^{1/2-\delta}$.  Then
\[
 \liminf\frac{\mathcal L b}{s^2}
 \geq\max\left\{\Gamma,\frac{15}{32}
                      +\frac{3\delta}{8}+\frac{3\delta^2}{16}\right\}.
\]
If each odd base has a prime factor of size $m^{o(1)}$, the
lower bound is $45/64$.
\end{corollary}

\begin{proof}
The $\Gamma$ bound is Corollary~\ref{cor:ma-15}.
On a subsequence with bounded normalized radical, $E=o(s)$,
the even position has $T_i\geq(1-o(1))s$, and both odd positions
have $T_i\geq(1/2+\delta-o(1))s$.
The right side of \eqref{eq:ma-integrated}, before ordering,
is the integral of a maximum of pairwise lower bounds, so is
nondecreasing in each $T_i$.  Inserting these three lower bounds,
dividing by $s^2$, and letting $\epsilon\downarrow0$ gives
the other constant.  When both least primes are $m^{o(1)}$,
all three $T_i\geq(1-o(1))s$ and the constant is
$(1+1/4+1/2+1/8)/(8/3)=45/64$.
\end{proof}

\begin{corollary}[Necessary structure at the joint lower boundary]
\label{cor:ma-boundary}
Suppose a sequence of primitive solutions with $m\to\infty$ satisfies
$\mathcal L b/s^2\to\Gamma$, and relabel the even position as $1$.
Then
\[
 \frac1s(\tau_1,\tau_2,\tau_3)\longrightarrow(x_*,1/2,1/2),
 \qquad n_i=m^{1+o(1)}\quad(i=1,2,3).
\]
Writing $t^*=(x_*,1/2,1/2)$, one also has
\[
 \frac{\omega(x_i)}{s/b}\longrightarrow t_i^*,
 \qquad \frac{d_i}{s/b}\longrightarrow t_i^* .
\]
The least prime divisor of each odd base is
$m^{1/2-x_*+o(1)}$.
\end{corollary}

\begin{proof}
Every convergent subsequence of the normalized $\tau_i$ attains
the unique minimum in Lemma~\ref{lem:ma-extremal}, giving the
first limit.  All its coordinates are positive.
The lower bound \eqref{eq:ma-joint-product} with $s_i\geq s$
and the upper bound for $bB$ are equal at the limiting point.
Keeping the actual $s_i$ thus forces $s_i/s\to1$ and
\[
 \sum_i s_i(bw_i-\tau_i)
 +\sum_i\int_0^\infty
          \bigl(bK_i(u)-(\tau_i-u)_+\bigr)\,du=o(s^2).
\]
Every summand is nonnegative.  Hence
$bw_i/s\to t_i^*$, and the inequalities
$\tau_i\leq bd_i\leq bw_i$ give the limits for $d_i$.

For an odd position $i$, put $c=1/2-x_*>0$.
Equation~\eqref{eq:ma-tau-pairs} and $v_\ell(x_i)\geq1$
show that its least prime $\ell_i$ satisfies
$\liminf\log\ell_i/s\geq c$.
If on a subsequence $\log\ell_i/s\geq c+\delta$ for some
$\delta>0$, use the least-prime version of
\eqref{eq:ma-joint-primes}.  Its limiting integral strictly
exceeds $F(t^*)$ on an initial interval of positive length
inside $[0,t_i^*]$, contradicting
$F(t^*)=\Gamma$.  Thus $\log\ell_i/s\to c$.
\end{proof}

\begin{remark}[Relation to the existing method]
The valuation product theorem and the approximation estimate are
external inputs, and high--low multiplicity separation is already
present in \cite{Pasten2023}.  The refinement here groups equal
multiplicities while retaining the distinct outer exponents,
chooses an independent threshold in each base, and combines the
valuation-product budget with a second budget for the sizes of
the supporting primes.  The explicit extremal problem produces
$\Gamma$ and the additional constants above.
The qualitative statement that $R$ eventually exceeds every fixed
power of $m$ already follows from \cite[Lemma~15.2]{Pasten2018};
it is not claimed as a new consequence here.
The estimates allow $R$ and $H$ to grow and do not bound the least
exponent without an additional upper bound on support.
\end{remark}

\section{Six auxiliary elliptic curves and a common Kummer field}
\label{sec:auxiliary-kummer}

Throughout this section, let $a,b,c$ be positive integers with
\[
 a+b=c,\qquad \gcd(a,b)=1.
\]
No perfect-power assumption is needed until explicitly stated. Set
$(X_1,X_2,X_3)=(a,b,-c)$, and interpret $(i,j,k)$ cyclically as
$(1,2,3)$, $(2,3,1)$, or $(3,1,2)$. Define
\begin{align}
 s_i&=-X_j/X_k,&
 B_i&=-s_i(1-s_i)^2,&
 C_i&=s_i^2(1-s_i)^3, \label{eq:kum-original-coefficients}\\
 E_{4,i}&:y^2=x^3+B_ix,&
 E_{6,i}&:y^2=x^3+C_i,&
 P_i&=(s_i(s_i-1),s_i(s_i-1)^2).
 \label{eq:kum-original-curves}
\end{align}
The same coordinate pair $P_i$ lies on both curves; when necessary,
$P_{4,i}$ and $P_{6,i}$ distinguish the two points. These curves are
nonsingular, with $j$-invariants $1728$ and $0$. The quotient maps
\begin{equation}
 \pi_{4,i}(x,y)=-x^2/B_i,\qquad
 \pi_{6,i}(x,y)=-x^3/C_i
 \label{eq:kum-quotient-maps}
\end{equation}
both send $P_i$ to $s_i$.

\begin{lemma}[Change of marked model]\label{lem:kum-marked-model}
For $s\ne0,1$, put $t=s/(s-1)$ and $u=s-1$. The changes of coordinates
$(x,y)\mapsto(u^2x,u^3y)$ identify the marked curves
\[
 y^2=x^3+t(1-t)x,\quad (t,t),
 \qquad
 y^2=x^3+t^2(1-t),\quad (t,t)
\]
with the respective curves in \eqref{eq:kum-original-curves} at parameter
$s$, including their marked points. For the cyclic roles above the three
$t$-parameters, in order, are
\begin{equation}
 (t_1,t_2,t_3)=(-b/a,c/b,a/c).
 \label{eq:kum-correct-t-roles}
\end{equation}
\end{lemma}
\begin{proof}
Direct calculation gives
\[
 u^4t(1-t)=-s(1-s)^2,\qquad
 u^6t^2(1-t)=s^2(1-s)^3,
\]
and $(u^2t,u^3t)=(s(s-1),s(s-1)^2)$.
\end{proof}

\begin{remark}\label{rem:kum-role-caution}
The ordering and choice of the three marked parameters matter. Replacing
$t$ by $1-t$ leaves $t(1-t)$ unchanged, but changes $t^2(1-t)$ by the
factor $(1-t)/t$. In particular, the alternative set
$(a/c,-a/b,-b/a)$ cannot be identified term by term with
\eqref{eq:kum-correct-t-roles} as marked rational elliptic curves without
an additional twist calculation. All statements below use the cyclic
roles in \eqref{eq:kum-original-curves}.
\end{remark}

\begin{theorem}[Common untwisting field]\label{thm:kum-common-field}
Let
\[
 F=\mathbb Q(\zeta_{12}),\qquad
 r=a/b,\qquad v=-c/b=-1-r,
 \qquad
 D=F(\alpha,\beta),\quad \alpha^{12}=r,\quad\beta^{12}=v.
\]
All six curves in \eqref{eq:kum-original-curves} become isomorphic over
$D$ to one of the two fixed curves
\[
 E_4^0:y^2=x^3+x,\qquad E_6^0:y^2=x^3+1.
\]
Moreover, $D/\mathbb Q$ is Galois,
\begin{equation}
 [D:F]\mid144,\qquad [D:\mathbb Q]\mid576.
 \label{eq:kum-degree-upper}
\end{equation}
Over $F$, the field obtained by adjoining fourth roots of all $B_i$ and
sixth roots of all $C_i$ is exactly $D$.
\end{theorem}
\begin{proof}
Since $\mu_{12}\subset F$, elementary Kummer theory gives
\eqref{eq:kum-degree-upper}; see \cite[Theorem~5.30]{MilneFT}.
The field $D$ is the splitting field over $\mathbb Q$ of the two rational
binomials together with the twelfth roots of unity, and is therefore
Galois over $\mathbb Q$.

For the models in Lemma~\ref{lem:kum-marked-model}, the coefficients and
choices of roots are as follows; $\zeta=\zeta_{12}$ is chosen so that
$\zeta^6=-1$.
\[
\begin{array}{c|c|c|c|c}
 i&t_i(1-t_i)&t_i^2(1-t_i)&\lambda_{4,i}&\lambda_{6,i}\\ \hline
 1&v/r^2&-v/r^3&\beta^3/\alpha^6&\zeta\beta^2/\alpha^6\\
 2&rv&-rv^2&\alpha^3\beta^3&\zeta\alpha^2\beta^4\\
 3&r/v^2&-r^2/v^3&\alpha^3/\beta^6&\zeta\alpha^4/\beta^6
\end{array}
\]
Here $\lambda_{4,i}^4=t_i(1-t_i)$ and
$\lambda_{6,i}^6=t_i^2(1-t_i)$. Dividing the coordinates by
$(\lambda_{\nu,i}^2,\lambda_{\nu,i}^3)$ gives the stated fixed models.
For the original models, use
$w_{\nu,i}=(s_i-1)\lambda_{\nu,i}$ instead.

Conversely, in the field generated by the six chosen roots, the ratios
$\rho_i=w_{4,i}/w_{6,i}$ satisfy
\[
 \rho_i^{12}=B_i^3/C_i^2=-1/s_i=X_k/X_j.
\]
Thus $\rho_1^{12}=v$ and $(\rho_1\rho_2)^{12}=r$. Since $F$ already
contains $\mu_{12}$, this field contains both $\beta$ and $\alpha$.
The explicit table gives the reverse inclusion.
\end{proof}

\begin{theorem}[Tame ramification and root discriminant]
\label{thm:kum-ramification}
For every rational prime $\ell\ge5$, put $m_\ell=v_\ell(abc)$.
The ramification index of $\ell$ in $D/\mathbb Q$ is
\begin{equation}
 e_\ell=\frac{12}{\gcd(12,m_\ell)}.
 \label{eq:kum-exact-ramification}
\end{equation}
Here $\gcd(12,0)=12$. Define
\[
 \mathcal B_{12}(a,b,c)=
 \prod_{\substack{\ell\mid abc\\\ell\ge5}}
 \ell^{\,1-\gcd(12,m_\ell)/12}.
\]
Writing $\operatorname{rd}(D)=|\operatorname{disc}(D)|^{1/[D:\mathbb Q]}$,
one has
\begin{equation}
 2\sqrt3\,\mathcal B_{12}(a,b,c)
 \ \le\ \operatorname{rd}(D)
 \ <\ 1728\,\mathcal B_{12}(a,b,c).
 \label{eq:kum-root-discriminant}
\end{equation}
If $a=x_1^{u_1}$, $b=x_2^{u_2}$, $c=x_3^{u_3}$ with positive integers
$x_i,u_i$, and $H=\log c$, then
\begin{align}
 \log\operatorname{rd}(D)
 &<\log1728+
 \sum_{i=1}^3\left(1-\frac{\gcd(12,u_i)}{12}\right)\log x_i
 \label{eq:kum-power-discriminant}\\
 &\le\log1728+H\sum_{i=1}^3
 \frac{1-\gcd(12,u_i)/12}{u_i}.\notag
\end{align}
\end{theorem}
\begin{proof}
The field $F$ is unramified at $\ell\ge5$. In a strict henselization at
such a prime, every unit has a twelfth root: the residue field is
algebraically closed and $12$ is invertible. Hence the ramification in
the two Kummer extensions depends only on their valuation vectors.
Primitivity gives, respectively,
\[
 (v_\ell(r),v_\ell(v))=(m_\ell,0),\quad
 (-m_\ell,-m_\ell),\quad(0,m_\ell)
\]
according as $\ell$ divides $a$, $b$, or $c$. The subgroup generated in
$\mathbb Q/\mathbb Z$ by these valuations divided by $12$ has order
$12/\gcd(12,m_\ell)$, proving \eqref{eq:kum-exact-ramification}.

All these extensions are tame. Their contribution to the root
discriminant is exactly $\ell^{1-1/e_\ell}$. For the remaining primes we
use the usual local different estimate
\begin{equation}
 \frac{d}{e}\le1-\frac1e+v_\ell(e),
 \label{eq:kum-different-bound}
\end{equation}
where $e$ is the absolute ramification index and the valuation on
$\mathbb Q_\ell$ sends $\ell$ to $1$. For completeness, pass to the
maximal unramified subfield and let an Eisenstein polynomial of degree
$e$ generate the totally ramified extension. The different is generated
by its derivative. Its derivative terms have distinct valuations modulo
$e$, so the least valuation occurs only once; in particular it is at
most the valuation $e-1+e v_\ell(e)$ of the leading derivative term.
This proves \eqref{eq:kum-different-bound}; compare
\cite[Chapter~III]{SerreLocalFields}.

At both $2$ and $3$, the ramification index in $F/\mathbb Q$ is $2$.
By \eqref{eq:kum-degree-upper}, the absolute index in $D$ divides
$288=2^5 3^2$. The contributions to $\operatorname{rd}(D)$ are therefore
strictly less than $2^6$ and $3^3$, respectively. This proves the upper
bound. The discriminant formula for the tower $D/F/\mathbb Q$, together
with $\operatorname{disc}(F)=144$, gives the lower bound, since
$\operatorname{rd}(F)=2\sqrt3$ and the already computed tame factors
occur outside $2,3$.

Finally, if $\ell\mid x_i$, then
$\gcd(12,u_i v_\ell(x_i))\ge\gcd(12,u_i)$. Bound
$\log\operatorname{rad}(x_i)$ by $\log x_i$, and then use
$u_i\log x_i\le H$, to obtain \eqref{eq:kum-power-discriminant}.
\end{proof}

\begin{remark}
If $u_i$ is a prime at least $5$, multiplication by $u_i$ does not change
$\gcd(12,v_\ell(x_i))$. Thus a large exponent alone does not remove
ramification at a fixed prime of the corresponding base. The degree
bound in Theorem~\ref{thm:kum-common-field} is uniform, whereas the
discriminant and ramified prime support still vary with $a,b,c$.
\end{remark}

\begin{proposition}[A degree lower bound and sharpness]
\label{prop:kum-degree-lower}
For $x\in\{a,b,c\}$, set
\[
 d_x=12/\gcd\bigl(12,\{v_\ell(x):\ell\ge5,\ \ell\mid x\}\bigr),
\]
with $d_x=1$ if the indicated set is empty. Then
\begin{equation}
 [D:F]\ge\frac{d_a d_b d_c}{\gcd(d_a,d_b,d_c)}.
 \label{eq:kum-degree-lower}
\end{equation}
In particular, $[D:F]=144$ if any two of $a,b,c$ each have a prime
divisor at least $5$ whose valuation is coprime to $12$. The upper bound
$144$ is attained among primitive positive sums, for example for
\[
 5^5+7^7=826668.
\]
\end{proposition}
\begin{proof}
Let $\mathcal R\subset(\mathbb Z/12\mathbb Z)^2$ be the subgroup of
relations $r^i v^j\in F^{\times12}$. Valuations above primes at least
$5$ force
\[
 d_a\mid i,\qquad d_c\mid j,\qquad d_b\mid i+j.
\]
Among pairs modulo $12$ the number satisfying these necessary
conditions is
\[
 \frac{144\gcd(d_a,d_b,d_c)}{d_a d_b d_c}.
\]
Indeed, on pairs with the first two divisibility conditions, the image
of $(i,j)\mapsto i+j\pmod{d_b}$ has size
$d_b/\gcd(d_a,d_b,d_c)$. Kummer duality gives
$[D:F]=144/|\mathcal R|$, proving the bound. The final example has
$d_a=d_b=12$. It establishes sharpness for primitive sums; no assertion
that its third term is a perfect power is intended.
\end{proof}

\begin{lemma}[Descent of divisibility]\label{lem:kum-prime-to-degree}
Let $L/K$ be a finite separable extension of degree $d$, let $E/K$ be an
elliptic curve, and let $m$ be a positive integer coprime to $d$. Then
\[
 E(K)\cap mE(L)=mE(K).
\]
Consequently, for the six original curves, every prime $q\ge5$, and
every $n\ge1$,
\[
 P_{\nu,i}\in q^nE_{\nu,i}(D)
 \quad\Longleftrightarrow\quad
 P_{\nu,i}\in q^nE_{\nu,i}(\mathbb Q).
\]
\end{lemma}
\begin{proof}
If $P=mQ$ with $Q\in E(L)$, the elliptic curve trace satisfies
$m\operatorname{Tr}_{L/K}(Q)=dP$. Choose integers $u,v$ with
$ud+vm=1$. Then
$u\operatorname{Tr}_{L/K}(Q)+vP\in E(K)$ is an $m$-division point of
$P$. The consequence uses $[D:\mathbb Q]\mid576$.
\end{proof}

\begin{remark}[Scope of the common field]\label{rem:kum-torsion-scope}
For $q\ge5$, put $B_q=F(E_4^0[q],E_6^0[q])$. The six actual
$q$-division fields are contained in $B_qD$, and
$[B_qD:B_q]\mid144$. This follows directly by transporting torsion
through the explicit untwisting isomorphisms. The field $D$ is
independent of $q$, but $B_q$ is not. A class-group condition on
$\mathbb Q(E_{\nu,i}[q])$ must therefore not be replaced by a condition
on the single bounded-degree field $D$.
\end{remark}

\subsection{Independence of the three marked roles}

The following statement concerns the generic maps and makes no assertion
about accidental relations after a particular arithmetic specialization.
The underlying occurrence of elliptic factors in Fermat Jacobians is
classical; see, for example, \cite{KoblitzRohrlich1978}. Here the maps and
the differential calculation are explicit.

\begin{proposition}[Geometric independence]\label{prop:kum-independence}
Over $\overline{\mathbb Q}$, let $\mathcal C$ be the smooth projective
Fermat curve with affine equation
\[
 \alpha^{12}+\beta^{12}+1=0.
\]
The six untwisted marked points define a morphism
\[
 \mathcal C\longrightarrow(E_4^0)^3\times(E_6^0)^3
\]
whose image is contained in no translate of a proper abelian subvariety.
\end{proposition}
\begin{proof}
For the first three maps, put $A=\alpha^3$, $B=\beta^3$, so that
$A^4+B^4+1=0$. The table in Theorem~\ref{thm:kum-common-field} gives
\[
 Q_{4,1}=(-B^{-2},-A^2B^{-3}),\quad
 Q_{4,2}=(-B^2A^{-2},-BA^{-3}),\quad
 Q_{4,3}=(-A^2,-AB^2).
\]
For the invariant differential $\omega=dX/(2Y)$ on $E_4^0$, the pullbacks
on the Fermat quartic are, respectively,
\begin{equation}
 A\frac{dA}{B^3},\qquad
 \frac{dA}{B^3},\qquad
 B\frac{dA}{B^3}.
 \label{eq:kum-quartic-differentials}
\end{equation}
They form a basis of its space of regular differentials.

For the remaining maps put $U=\alpha^2$, $V=\beta^2$, so that
$U^6+V^6+1=0$. Writing $\zeta=\zeta_{12}$, one obtains
\[
\begin{split}
 Q_{6,1}&=(-\zeta^{-2}V^{-2},-\zeta^{-3}U^3V^{-3}),\\
 Q_{6,2}&=(-\zeta^{-2}V^2U^{-2},-\zeta^{-3}U^{-3}),\\
 Q_{6,3}&=(-\zeta^{-2}U^2,-\zeta^{-3}V^3).
\end{split}
\]
The pullbacks of $dX/(2Y)$ on $E_6^0$ are
\begin{equation}
 \zeta U^2\frac{dU}{V^5},\qquad
 \zeta V\frac{dU}{V^5},\qquad
 \zeta UV^2\frac{dU}{V^5}.
 \label{eq:kum-sextic-differentials}
\end{equation}
These are three distinct monomials in the standard basis
$U^aV^b\,dU/V^5$, $a+b\le3$, of regular differentials on the smooth
plane sextic. They are linearly independent. Pullback from either
Fermat curve to $\mathcal C$ is injective on differentials in
characteristic zero.

Every endomorphism of either fixed elliptic curve acts on its invariant
differential by a scalar, and a nonzero endomorphism has nonzero scalar.
Thus neither triple of maps satisfies a nonzero endomorphism relation
modulo a constant point. Finally, $E_4^0$ and $E_6^0$ are not isogenous:
their endomorphism algebras are the distinct imaginary quadratic fields
$\mathbb Q(i)$ and $\mathbb Q(\sqrt{-3})$. A proper abelian subvariety of
their product of powers has, up to isogeny, a nonzero quotient of one
of these two types. Such a quotient would give one of the excluded
relations. This proves the proposition.
\end{proof}

\section{A class-group obstruction retaining the full prime multiplicities}
\label{sec:classgroup-mass}

We retain the six marked curves of
\eqref{eq:kum-original-curves}. In particular, $X_1=a$, $X_2=b$,
and $X_3=-c$ denote the signed power values, not their bases.
This section uses complex multiplication
only for these auxiliary elliptic curves. It imposes no complex
multiplication hypothesis on a Jacobian attached to the original
equation. The relation between unramified Kummer extensions and
equivariant class-group quotients is an established method; in
particular, see Dainobu \cite{Dainobu2024}. We give the required
first-layer argument explicitly, and combine it with a simultaneous
local divisibility calculation and a height budget for six rational
points. No conclusion here requires an elliptic-unit index formula.

\subsection{The local divisibility depth}

\begin{lemma}\label{lem:mass-local-division}
Let $q\ge7$ be a prime dividing $X_i$, and put
\[
 r_q=v_q(X_i)=v_q(abc)\ge3,\qquad
 k_q=\left\lfloor\frac{r_q-1}{2}\right\rfloor.
\]
For each $\nu\in\{4,6\}$,
\begin{equation}
 E_{\nu,i}(\mathbb Q_q)[q]=0,
 \qquad
 P_{\nu,i}\in q^{k_q}E_{\nu,i}(\mathbb Q_q).
 \label{eq:mass-local-depth}
\end{equation}
\end{lemma}
\begin{proof}
Primitivity gives $1-s_i=q^{r_q}u$ with
$u\in\mathbb Z_q^\times$ and $s_i\equiv1\pmod q$. Write $s=s_i$,
$r=r_q$, and pass to $L=\mathbb Q_q(w)$, where $w^2=q^r$.
This extension has ramification index at most $2$ and residue field
$\mathbb F_q$. Divide the coordinates by $w^2,w^3$. The resulting
coefficients are
\[
 B_i/w^4=-su^2,\qquad C_i/w^6=s^2u^3.
\]
Both models have good reduction, since $q\ge7$ and these coefficients
are units. The marked point becomes
\[
 (x',y')=\left(-su,s q^{r/2}u^2\right),
\]
where $q^{r/2}$ denotes $w$. Its reduction is the nonzero point of
order $2$ with coordinates $(-\overline u,0)$.

There is a unique point $T\in E_{\nu,i}(L)[2]$ lifting this reduced
point. Indeed, the derivative of the cubic at the reduced root is
$2\overline u^2$ or $3\overline u^2$, and is nonzero. Translation by
$T$ identifies its residue disk with the formal group at the origin.
The coordinate $y'$ is a local parameter in this disk, with a unit
linear coefficient, so the formal parameter of $P_{\nu,i}-T$ has
valuation exactly $r/2$, where $v_q(q)=1$.

The finite reduction group has even order and, by the Hasse bound,
\[
 \#\widetilde E_{\nu,i}(\mathbb F_q)
 \le(1+\sqrt q)^2<2q.
\]
Its order is therefore prime to $q$. On the formal group over $L$, the
formal logarithm is an isometric isomorphism for parameters of
valuation greater than $1/(q-1)$; see
\cite[Chapters~IV, V, and VII]{SilvermanAEC}. Every nonzero parameter
in its maximal ideal has valuation at least $1/2>1/(q-1)$.
Consequently $E_{\nu,i}(L)[q]=0$.

Divide the logarithm of $P_{\nu,i}-T$ by $q^{k_q}$. Its valuation is
$r/2-k_q\ge1/2$, so it remains in the domain of the inverse logarithm.
Let $R$ be the resulting formal-group point. As $q^{k_q}$ is odd,
\[
 [q^{k_q}](T+R)=T+(P_{\nu,i}-T)=P_{\nu,i}.
\]
This division point is unique over $L$, because $E_{\nu,i}(L)[q]=0$.
It is therefore fixed by $\operatorname{Gal}(L/\mathbb Q_q)$ when
viewed on the original curve, and descends to $\mathbb Q_q$.
The vanishing of $E_{\nu,i}(\mathbb Q_q)[q]$ follows as well.
\end{proof}

\subsection{First-layer class groups detect every missing rational layer}

\begin{lemma}\label{lem:mass-CM-representation}
Let $E/\mathbb Q$ have $j(E)=0$ or $1728$, let $q\ge7$ be prime, and
put $K=\mathbb Q(E[q])$, $G=\operatorname{Gal}(K/\mathbb Q)$.
Then $q\nmid|G|$, the $G$-module $E[q]$ is absolutely irreducible,
and $K$ contains the imaginary quadratic complex multiplication field
of $E$.
\end{lemma}
\begin{proof}
Let $K_0=\mathbb Q(\sqrt{-3})$ or $\mathbb Q(i)$, respectively. All
endomorphisms of $E$ are defined over $K_0$, and their ring is its full
ring of integers $\mathcal O$. Since $q$ is unramified in $K_0$, its
action identifies $E[q]$ with a free rank-one module over the quadratic
\'{e}tale algebra $\mathcal O/q\mathcal O$. The image of
$G_{K_0}$ lies in its unit group, a split or nonsplit Cartan, and the
image of $G_{\mathbb Q}$ lies in the normalizer of that Cartan. The
normalizer has order $2(q-1)^2$ or $2(q^2-1)$, prime to $q$.

The determinant is the cyclotomic character. Since
$K_0\cap\mathbb Q(\mu_q)=\mathbb Q$, its image on $G_{K_0}$ is all
of $\mathbb F_q^\times$. In particular this image contains an element
with nonsquare determinant, which cannot be a scalar. Over
$\overline{\mathbb F}_q$ such a Cartan element has two distinct
eigenlines. Complex conjugation exchanges the two lines, because it
acts by the nontrivial automorphism on $\mathcal O/q\mathcal O$.
No line is therefore invariant under the full image, proving absolute
irreducibility.

Finally, an element acting trivially on $E[q]$ cannot act nontrivially
on the complex multiplication endomorphisms. In the two cases, the
difference of a chosen generator and its conjugate is $2i$ or
$\sqrt{-3}$, invertible modulo $q$. The kernel of the torsion
representation is consequently contained in $G_{K_0}$, so $K$ contains
$K_0$.
\end{proof}

\begin{proposition}[A first-layer obstruction]\label{prop:mass-first-layer}
Under the hypotheses of Lemma~\ref{lem:mass-local-division}, fix
$\nu\in\{4,6\}$ and write $E=E_{\nu,i}$, $P=P_{\nu,i}$,
$K=\mathbb Q(E[q])$, and $G=\operatorname{Gal}(K/\mathbb Q)$.
If
\begin{equation}
 \operatorname{Hom}_{\mathbb F_q[G]}
 \bigl(\operatorname{Cl}(K)/q\operatorname{Cl}(K),E[q]\bigr)=0,
 \label{eq:mass-no-class-quotient}
\end{equation}
then $P\in q^{k_q}E(\mathbb Q)$.

More precisely, if this rational divisibility fails, there exists a
Galois extension $N/\mathbb Q$ containing $K$, such that $N/K$ is
everywhere unramified, every prime above $q$ splits completely in
$N/K$, and
\begin{equation}
 \operatorname{Gal}(N/K)\simeq E[q]
 \quad\text{as }\mathbb F_q[G]\text{-modules}.
 \label{eq:mass-unramified-quotient}
\end{equation}
\end{proposition}
\begin{proof}
Suppose $P\notin q^{k_q}E(\mathbb Q)$. Among $0\le a<k_q$, choose
the largest $a$ for which $P=q^aQ$ with $Q\in E(\mathbb Q)$.
Then $Q\notin qE(\mathbb Q)$. By
Lemma~\ref{lem:mass-local-division}, there is $R\in E(\mathbb Q_q)$
with $P=q^{k_q}R$, and $E(\mathbb Q_q)[q]=0$. It follows that
$Q=q^{k_q-a}R$, and in particular $Q\in qE(\mathbb Q_q)$.

Since $q\nmid[K:\mathbb Q]$, the trace argument of
Lemma~\ref{lem:kum-prime-to-degree} shows $Q\notin qE(K)$. Let
$N=K([q]^{-1}Q)$ be the field generated by all $q$-division points of
$Q$. It is Galois over $\mathbb Q$, and its nonzero translation group
$\operatorname{Gal}(N/K)$ is a $G$-stable subspace of $E[q]$.
Lemma~\ref{lem:mass-CM-representation} implies that it is all of
$E[q]$.

We check ramification place by place. At $q$, a division point of $Q$
already lies in $E(\mathbb Q_q)$. Since $K$ contains $E[q]$, all
division points lie in each corresponding completion of $K$; hence
every prime above $q$ splits completely in $N/K$.
At a prime $\ell\ne q$ of good reduction for $E$, the multiplication
map $[q]$ on the good integral model is finite \'{e}tale. Its fiber
above $Q$ is therefore unramified after completion and base change
to $K$.

At a prime $\ell\ne q$ of bad reduction, the integral value of $j(E)$
rules out multiplicative reduction, so the reduction is additive.
The reduction filtration of $E(\mathbb Q_\ell)$ has a pro-$\ell$
formal subgroup, a smooth connected quotient of order $\ell$, and a
component group of order at most $4$; see
\cite[Chapter~VII]{SilvermanAEC}. Multiplication by $q\ge7$ is an
automorphism on all three, and hence on $E(\mathbb Q_\ell)$.
Thus $Q\in qE(\mathbb Q_\ell)$ and $N/K$ also splits at these
places. There are no real places of $K$ by
Lemma~\ref{lem:mass-CM-representation}.

The extension $N/K$ is consequently abelian and everywhere unramified.
The Artin map gives a surjection
$\operatorname{Cl}(K)/q\operatorname{Cl}(K)\twoheadrightarrow E[q]$.
It is equivariant for $G$, since the Artin map respects conjugation.
This contradicts \eqref{eq:mass-no-class-quotient} and proves both
assertions.
\end{proof}

\begin{remark}\label{rem:mass-first-layer-scope}
Only the first-layer field $\mathbb Q(E[q])$ occurs in this proposition.
The rational point $Q$ depends on the last rationally divisible layer,
but the class-group condition does not. No passage from a class-group
quotient at level $q^t$ to one at level $q$ is used.
One can equivalently quotient the class group by the classes of primes
above $q$: every equivariant map to $E[q]$ already kills those classes.
Indeed, the class of a prime is fixed by its decomposition group, while
the corresponding invariants in $E[q]$ equal
$E(\mathbb Q_q)[q]=0$.
\end{remark}

\subsection{An explicit height budget on the rational division points}

\begin{lemma}\label{lem:mass-lattes-height}
Define degree-four rational maps on $\mathbb P^1$ by
\[
 f_4(z)=\frac{(z+1)^4}{16z(z-1)^2},\qquad
 f_6(z)=\frac{z(z+8)^3}{64(z-1)^3}.
\]
For either map put
\[
 \widehat h_\nu(z)=\lim_{n\to\infty}4^{-n}h(f_\nu^n(z)),
 \qquad
 C_- =\frac{\log(8192\cdot46656)}{3},
 \qquad
 \delta=4^{-20\,000\,000},
\]
where $h([A:D])=\log\max(|A|,|D|)$ for relatively prime rational
integral coordinates. For every $z\in\mathbb P^1(\mathbb Q)$,
\begin{equation}
 h(z)-C_-\le\widehat h_\nu(z)\le h(z)+\log9.
 \label{eq:mass-height-comparison}
\end{equation}
Every rational point that is not preperiodic for $f_\nu$ satisfies
$\widehat h_\nu(z)>\delta$.

If $H=\log c>10$ and $P_{\nu,i}\in mE_{\nu,i}(\mathbb Q)$ for a
positive integer $m$, then
\begin{equation}
 m^2\le\frac{H+3}{\delta}.
 \label{eq:mass-division-budget}
\end{equation}
\end{lemma}
\begin{proof}
For completeness we record elementary bounds that give all constants.
For relatively prime integers $A,D$, put $M=\max(|A|,|D|)$. Homogeneous
pairs defining the two maps are
\[
 ((A+D)^4,16AD(A-D)^2),\qquad
 (A(A+8D)^3,64D(A-D)^3).
\]
For the first pair, the common divisor is at most $64$. No odd prime
can divide both entries. When $A,D$ are both odd, one of $A+D,A-D$
has $2$-adic valuation exactly $1$, which bounds the common $2$-part
by $2^6$; the other parity cases are immediate. Before cancellation,
the maximum of the two absolute values lies between $M^4/16$ and
$64M^4$. For the lower bound, if $|A+D|\ge M/2$ use the first entry;
otherwise $A,D$ have opposite signs, the smaller absolute value exceeds
$M/2$, and the second entry suffices.

For the second pair, the common divisor is at most
$64\cdot3^6=46656$. Away from $2,3$ a common prime would divide
$A-D$ and $A+8D$, hence $9D$, contrary to primitivity. At $2$, if $A$
is odd the numerator is odd; if $A$ is even, $D$ and $A-D$ are odd,
so the denominator has valuation $6$. At $3$, a nontrivial common
factor requires $A,D$ to be units, and
$\min(v_3(A-D),v_3(A+8D))\le2$ since their difference is $9D$.
This bounds the common $3$-part by $3^6$.

Before cancellation the second maximum is at most $729M^4$ and at
least $M^4/8192$. To see the lower bound, if $|D|\le M/16$ then
$|A|=M$ and $|A+8D|\ge M/2$. Otherwise, if $|A-D|\ge M/32$ use
the denominator. In the remaining case $|A|>M/32$ and
$|A+8D|>17M/32$, so the numerator suffices. The projective boundary
cases satisfy the same estimates by direct substitution. Consequently
both maps satisfy
\[
 4h(z)-\log(8192\cdot46656)
 \le h(f_\nu(z))\le4h(z)+\log729.
\]
Telescoping proves existence of the limit and
\eqref{eq:mass-height-comparison}.

Suppose $\widehat h_\nu(z)\le\delta$. For every
$0\le n\le20\,000\,000$, the height comparison gives
\[
 h(f_\nu^n(z))\le1+C_-<\log2000.
\]
The last strict inequality follows, for example, from $e<11/4$ and
the exact integer inequality
\[
 11^3\cdot8192\cdot46656<4^3\cdot2000^3.
\]
There are fewer than $8\,000\,000$ points of
$\mathbb P^1(\mathbb Q)$ with this height bound: use a positive
denominator at most $1999$, a numerator of absolute value at most
$1999$, and the point at infinity. Among the
$20\,000\,001$ iterates two must coincide. Thus $z$ is preperiodic.
This proves the claimed positive gap for all other rational points.

Direct duplication on the elliptic curves gives
\[
 \pi_{\nu,i}([2]Q)=f_\nu(\pi_{\nu,i}(Q)).
\]
Multiplication by $m$ commutes with the finite complex multiplication
automorphism group defining $\pi_{\nu,i}$, so it induces a rational
map $g_m$ of degree $m^2$ on the quotient, defined over $\mathbb Q$.
It commutes with $f_\nu$. Applying
$h(g_m(z))=m^2h(z)+O(1)$ to the iterates and taking limits gives
\[
 \widehat h_\nu(\pi_{\nu,i}([m]Q))
 =m^2\widehat h_\nu(\pi_{\nu,i}(Q)).
\]
This is the usual elliptic quotient construction of a Latt\`es map;
see \cite{MilnorLattes}.

The three parameters satisfy $H-\log2\le h(s_i)\le H$. For $H>10$
their canonical heights are positive by
\eqref{eq:mass-height-comparison}. If $P_{\nu,i}=[m]Q$ with
$Q\in E_{\nu,i}(\mathbb Q)$, then
$\pi_{\nu,i}(Q)\in\mathbb P^1(\mathbb Q)$ has positive canonical
height, and the preceding gap and multiplication identity give
\[
 m^2\delta<\widehat h_\nu(s_i)\le H+\log9<H+3.
\]
This implies \eqref{eq:mass-division-budget}.
\end{proof}

\begin{theorem}[Full-multiplicity class-group obstruction]
\label{thm:mass-obstruction}
Let $a,b,c$ be positive coprime integers with $a+b=c$ and $H=\log c>10$.
Assume that $v_q(abc)\ge3$ for every prime $q\ge7$ dividing $abc$;
in particular, this holds when all three terms are perfect powers
with exponents at least $3$.

For such a prime $q$, let $i(q)$ be the unique index with $q\mid X_i$,
and put
\[
 K_{\nu,i,q}=\mathbb Q(E_{\nu,i}[q]),\qquad
 G_{\nu,i,q}=\operatorname{Gal}(K_{\nu,i,q}/\mathbb Q).
\]
Let $S_*$ consist of those $q\ge7$ dividing $abc$ for which, for
\emph{both} $\nu=4,6$, the module
\[
 \operatorname{Cl}(K_{\nu,i(q),q})/q\operatorname{Cl}(K_{\nu,i(q),q})
\]
admits a nonzero $G_{\nu,i(q),q}$-equivariant homomorphism to
$E_{\nu,i(q)}[q]$. Set $S_f=\{2,3,5\}\cup S_*$ and
$\delta=4^{-20\,000\,000}$. Then
\begin{equation}
 M:=\sum_{q\notin S_f}v_q(abc)\log q
 \ \le\ 12\log\left(\frac{H+3}{\delta}\right).
 \label{eq:mass-main}
\end{equation}
All fields and modules in the definition of $S_*$ are first-layer
objects. The constant $\delta$ is absolute, independent of the triple
and of its exponents.
\end{theorem}
\begin{proof}
For each prime counted in $M$, at least one of the two homomorphism
spaces is zero. Proposition~\ref{prop:mass-first-layer} therefore
provides
$P_{\nu,i}\in q^{k_q}E_{\nu,i}(\mathbb Q)$ for at least one of the
six marked points. Assign $q$ to one such point.

For each fixed point, the divisors $q^{k_q}$ arising from its assigned
primes are pairwise coprime and may be multiplied: in any abelian
group $A$, Bezout's identity gives $mA\cap nA=mnA$ when
$\gcd(m,n)=1$. Thus the point is divisible over $\mathbb Q$ by
$m=\prod q^{k_q}$, and Lemma~\ref{lem:mass-lattes-height} gives
\[
 2\sum_{q\text{ assigned}}k_q\log q
 \le\log((H+3)/\delta).
\]
For every integer $r\ge3$,
$r\le4\lfloor(r-1)/2\rfloor$. Hence the full prime multiplicities
assigned to one point contribute at most
$2\log((H+3)/\delta)$ to $M$. There are six points, proving
\eqref{eq:mass-main}.
\end{proof}

\begin{corollary}\label{cor:mass-logarithmic-budget}
In the notation of Theorem~\ref{thm:mass-obstruction}, put
$K_*=12(1+\log(1/\delta))$. Then
\[
 M\le K_*(1+\log H).
\]
\end{corollary}
\begin{proof}
For $H>10$, $\log(H+3)\le\log H+1$; substitute this into
\eqref{eq:mass-main}.
\end{proof}

\begin{remark}[What remains to obtain a uniform height bound]
Theorem~\ref{thm:mass-obstruction} is an unconditional necessary
condition on every indicated primitive sum. It bounds the full
multiplicity outside an explicitly defined exceptional support; it
does not bound that support. To deduce uniform effective finiteness
from it, an additional bound on the support where both class-group
obstructions occur is required. Such a hypothesis can be combined
with effective $S$-unit estimates. No general bound on $S_*$, and no
resolution of Beal's conjecture, is asserted here.
\end{remark}

\section{A height bound from a full-valuation budget}
\label{sec:full-valuation-terminal}

Let $a,b,c$ be pairwise coprime positive integers with $a+b=c$, and
write $H=\log c$.  Choose a finite set of rational primes
\[
 S_f=\{P_1>P_2>\cdots>P_t\}\supseteq\{2,3,5\},
\]
where every prime of $S_f\setminus\{2,3,5\}$ divides $abc$.
Define the complete mass outside this set by
\[
 M_S=\sum_{\substack{\ell\mid abc\\\ell\notin S_f}}
                           v_\ell(abc)\log\ell.
\]
Define, separately, the weighted support inside the set by
\[
 \mathcal W(S_f)=\left(\prod_{i=3}^tP_i\right)
                                      \log P_1\log P_2,
 \qquad L_H=1+\log H.
\]
The distinction between $M_S$ and the radical of the omitted primes is
essential: the coefficients of the resulting unit equation contain
their full valuations.

\begin{lemma}[Exact rational unit-equation interface]
\label{lem:st-interface}
Let $\log^*x=\max(1,\log x)$ and put
\[
 F(S_f)=(t+1)^5(16e)^{4t+7}
 \frac{P_3}{\log^*P_3}
 \left(1+\frac{\log^*\log P_1}{\log^*P_3}\right)
 \prod_{i=1}^t\log P_i.
\]
Then
\begin{equation}\label{eq:st-interface}
 H\leq M_S+F(S_f)\max(M_S,1).
\end{equation}
\end{lemma}

\begin{proof}
Write $a=Aa_0$, $b=Bb_0$, $c=Cc_0$, where $a_0,b_0,c_0$
are supported on $S_f$ and $A,B,C$ contain the full complementary
prime-power parts.  Then $\log(ABC)=M_S$ and
\[
 \alpha x+\beta y=1,\qquad
 \alpha=A/C,\quad\beta=B/C,\quad x=a_0/c_0,\quad y=b_0/c_0.
\]
The two variables are rational $S_f$-units and
$h(\alpha),h(\beta)\leq M_S$.  In Gy\H{o}ry's theorem
\cite[Theorem~1]{Gyory2019}, specialize the number field to
$\mathbb Q$: degree one, unit rank zero, class number one, and
$S$-regulator $\prod_i\log P_i$.  Its bound is precisely
$\max(h(x),h(y))<F(S_f)\max(M_S,1)$.
As $\gcd(a,c)=1$, $h(a/c)=\log c=H$.  The height inequality
$h(\alpha x)\leq h(\alpha)+h(x)$ proves
\eqref{eq:st-interface}.
\end{proof}

\begin{lemma}\label{lem:st-absorption}
Put
\[
 b_*=32\cdot48^4,
 \qquad C_*=48^7b_*^{\,b_*^2+3}.
\]
For $H\geq\log5$,
\[
 F(S_f)\leq2C_*\mathcal W(S_f)L_H.
\]
\end{lemma}

\begin{proof}
Since $(t+1)^5\leq32^t$ and $16e<48$, the portion of $F(S_f)$
without its parenthesis is at most
\[
 48^7b_*^3\mathcal W(S_f)
             \prod_{i=4}^t\frac{b_*\log P_i}{P_i}.
\]
For $P_i\geq b_*^2$ the corresponding factor is at most one.
For smaller primes it is at most $b_*$, and at most $b_*^2$
distinct primes can occur.  This bounds the product by
$b_*^{b_*^2}$.  Finally $P_1\leq e^H$, including the artificially
adjoined primes $2,3,5$, since $H\geq\log5$.  Hence the parenthesis
is at most $2(1+\log H)$.
\end{proof}

\begin{theorem}[A logarithmic support window]
\label{thm:st-window}
Fix effective $K,T\geq1$ and $\delta>0$.  All triples satisfying
\[
 M_S\leq K(1+\log H),\qquad
 \mathcal W(S_f)\leq\frac{TH}{(1+\log H)^{2+\delta}}
\]
have
\[
 H\leq\max\left\{\log5,16K^2,
        \exp\bigl((4C_*KT)^{1/\delta}-1\bigr)\right\}.
\]
The set $S_f$ may vary arbitrarily subject to its definition above.
\end{theorem}

\begin{proof}
For $H\geq\log5$, the preceding lemmas give
$H\leq KL_H+2C_*K\mathcal W(S_f)L_H^2$.
For $H\geq1$, $L_H\leq2\sqrt H$.  Therefore if
$H\geq16K^2$, the first term is at most $H/2$, whence
$H\leq4C_*K\mathcal W(S_f)L_H^2$.  Insert the support condition
to obtain $L_H^\delta\leq4C_*KT$.
\end{proof}

\begin{remark}
The large absolute constant is used only to remove hidden dependence
on the cardinality of $S_f$.  For a given set, using $F(S_f)$ directly
is more informative.  For instance, if $H\geq1$,
$M_S\leq KL_H$, and $F(S_f)\leq\theta H/L_H$ with
$0\leq\theta<1/K$, then
$H\leq4(K/(1-K\theta))^2$.
An argument establishing $M_S\leq12\log((H+3)/d_0)$ for $H>10$
and a fixed effective $0<d_0\leq1$ supplies the theorem's hypothesis
with $K=12(1+\log(1/d_0))$:
$\log(H+3)\leq1+\log H$ and
$L_H+\log(1/d_0)\leq(1+\log(1/d_0))L_H$.
Theorem~\ref{thm:mass-obstruction} provides this mass bound, with its
specified exceptional set and $d_0=4^{-20\,000\,000}$.
\end{remark}

\begin{corollary}[The double-obstruction support criterion]
\label{cor:st-classgroup}
Use the curves and the exceptional set $S_f$ of
Theorem~\ref{thm:mass-obstruction}. Put
\[
 d_0=4^{-20\,000\,000},\qquad K_*=12(1+\log(1/d_0)).
\]
For fixed effective $T\geq1$ and $\eta>0$, every indicated primitive
power triple satisfying
\[
 \mathcal W(S_f)\leq\frac{TH}{(1+\log H)^{2+\eta}}
\]
has
\[
 H\leq\max\left\{10,16K_*^2,
       \exp\bigl((4C_*K_*T)^{1/\eta}-1\bigr)\right\}.
\]
\end{corollary}
\begin{proof}
For $H>10$, Corollary~\ref{cor:mass-logarithmic-budget} supplies
the mass hypothesis of Theorem~\ref{thm:st-window}. Apply that
theorem with $K=K_*$ and $\delta=\eta$.
The remaining triples have $H\leq10$.
\end{proof}

\section{A coefficient-field obstruction from mixed Hodge signatures}
\label{sec:mixed-field}

This section concerns a family of cyclic covers over the complex numbers.
In particular, its conclusions do not assume an integral solution of a
generalized Fermat equation, complex multiplication, or an abc inequality.
The term ``mixed'' below means that an eigenspace has both Hodge types
$(1,0)$ and $(0,1)$; the ambient Hodge structure is pure of weight one.

Let $p<q<r$ be distinct odd primes, put $N=pqr$, and define
\[
 (\beta_0,\beta_1,\beta_t,\beta_\infty)
 =\frac12\left(1+\frac1p-\frac1q-\frac1r,
 1-\frac1p+\frac1q-\frac1r,
 1+\frac1p+\frac1q+\frac1r,
 1-\frac1p-\frac1q+\frac1r\right).
\]
All four weights lie in $(0,1)$, their sum is $2$, and their reduced
denominators are $N$. For $t\in\mathbb C\setminus\{0,1\}$ let $C_t$ be
the smooth projective model of
\[
 y^N=x^{N\beta_0}(x-1)^{N\beta_1}(x-t)^{N\beta_t}.
\]
The primitive part $V_t$ of $H^1(C_t,\mathbb Q)$ is a rank-two
$F=\mathbb Q(\zeta_N)$-Hodge structure. We identify the embeddings of
$F$ with $G=(\mathbb Z/N\mathbb Z)^\times$. Up to replacing $j$ by
$-j$, the holomorphic multiplicity at $j$ is
\begin{equation}\label{eq:mixed-dj}
 d_j=-1+\sum_{i\in\{0,1,t,\infty\}}\{j\beta_i\}\in\{0,1,2\}.
\end{equation}
This is the usual eigenspace formula for cyclic covers
\cite[\S\S2,4]{Moonen2010}. In particular, $d_j+d_{-j}=2$.
The set
\[
 J=\{j\in G:d_j=1\},\qquad
 S=\{u\in G:uJ=J\},\qquad F_{\rm mix}=F^S
\]
is independent of $t$. The field $F_{\rm mix}$ records just the
locations of the mixed eigenspaces, not their periods.

\begin{theorem}\label{thm:mixed-field-growth}
For every triple of distinct odd primes $p<q<r$,
\[
 [F_{\rm mix}:\mathbb Q]\ge\frac{r-1}{4}.
\]
If $p\ge67$, then
\[
 \mathbb Q(\zeta_p)^+\subseteq F_{\rm mix},
 \qquad [F_{\rm mix}:\mathbb Q]\ge\frac{p-1}{2}.
\]
Moreover, if a subfield $K_0\subseteq F$ and a rank-three
$K_0$-Hodge structure $W$ satisfy
\[
 W\otimes_{K_0}F\simeq\operatorname{End}^0_F(V_t)
\]
as $F$-Hodge structures, where the superscript $0$ denotes the
trace-zero part, then $F_{\rm mix}\subseteq K_0$.
\end{theorem}

\begin{proof}
For an odd prime $s$ write
\[
 \mathcal X_s=\left\{\frac1s,\frac3s,\ldots,\frac{s-2}{s}\right\}.
\]
Choose the representative of $j$ modulo $2N$ to be odd. Its residue
modulo $2s$ has a unique representative in $(-s,s)$; this is odd and
nonzero. Let $x,y,z$ be the absolute values of these representatives,
divided by $p,q,r$ respectively. The Chinese remainder theorem makes
$(x,y,z)$ uniform on
$\mathcal X_p\times\mathcal X_q\times\mathcal X_r$, with eight equally
many local choices of signs. Changing two signs permutes the four
fractional-part expressions in \eqref{eq:mixed-dj}. Changing all three
signs replaces all four fractional parts by their complements and
sends $d_j$ to $2-d_j$. Thus membership in $J$ depends only on
$(x,y,z)$.

For positive $x,y,z$, the four expressions before taking fractional
parts are
\[
 \frac{1+x-y-z}{2},\quad\frac{1-x+y-z}{2},\quad
 \frac{1+x+y+z}{2},\quad\frac{1-x-y+z}{2}.
\]
At most one of the first, second and fourth expressions is negative.
Directly taking fractional parts shows that $d_j=1$ precisely on the
union of the four disjoint regions
\[
 x+y+z<1,\quad x+y-z>1,\quad x+z-y>1,\quad y+z-x>1.
\]
No equality occurs on the three prime grids: after multiplication by
$pqr$, reduction modulo any one of the primes would make its
corresponding nonzero numerator divisible by that prime. For fixed
$x,y$ the same condition is
\begin{equation}\label{eq:mixed-sections}
 z<|1-x-y|\quad\hbox{or}\quad z>1-|x-y|.
\end{equation}
The two intervals are disjoint, since
$|1-x-y|+|x-y|\le1$ on the unit square. Their total length is
\[
 \ell_x(y)=|1-x-y|+|x-y|.
\]
Consequently the continuous marginal is
\begin{equation}\label{eq:mixed-continuous-marginal}
 f(x)=\int_0^1\ell_x(y)\,dy=x^2+(1-x)^2.
\end{equation}

We first prove the bound involving the largest prime. Fix
$x=1/p$ and $y=1/q$. The pure $r$-coordinate consists of the odd
integers in the open interval
\[
 r(1-x-y)<a<r(1-x+y).
\]
Call this arithmetic progression $B$, and write $m_0=|B|$.
Its interval has length $2r/q>2$, so $B$ is nonempty. It is
contained in $(0,r)$ and does not contain $1$, because
$1/p+1/q+1/r<1$. Thus
$1\le m_0\le(r-3)/2$.
Let $G_r\subseteq G$ be the subgroup acting only in the
$r$-coordinate. If $u\in S\cap G_r$, multiplication by $u$
preserves the unsigned residue classes of $B$. Suppose
$u^4\ne1\pmod r$. Then $u^2\ne1$ as well, and invariance of
the second and fourth power sums gives
\[
 \sum_{a\in B}a^2=\sum_{a\in B}a^4=0\pmod r.
\]
Let $t_0$ be the midpoint of $B$. Its centered terms are
$2i-m_0+1$, $0\le i<m_0$. Elementary power sums give
\[
 \frac{1}{m_0}\sum_{a\in B}a^2
 =t_0^2+\frac{m_0^2-1}{3},
\]
\[
 \frac{1}{m_0}\sum_{a\in B}a^4
 =t_0^4+2t_0^2(m_0^2-1)
       +\frac{(m_0^2-1)(3m_0^2-7)}{15}.
\]
All denominators are invertible modulo $r\ge7$. Substitution
of the first zero sum in the second gives
\[
 -\frac4{45}(m_0^2-1)(4m_0^2-1)=0\pmod r.
\]
If $m_0\ge2$, the range $m_0\le(r-3)/2$ makes every factor
on the left nonzero modulo $r$. If $m_0=1$, the second-power
sum of its nonzero singleton is already nonzero. Both cases
contradict the assumed vanishing. Hence every $u\in S\cap G_r$
satisfies $u^4=1$, and $|S\cap G_r|\le4$. Therefore
\[
 [F_{\rm mix}:\mathbb Q]=[G:S]
 \ge [G_r:S\cap G_r]\ge\frac{r-1}{4}.
\]

For the asserted subfield inclusion we use a different argument
based on the marginal \eqref{eq:mixed-continuous-marginal}.

The empirical distribution on $\mathcal X_s$ has discrepancy at most
$2/s$ from Lebesgue measure on $[0,1]$. Indeed, at successive grid
points its distribution function takes the values $2k/(s-1)$,
and comparison with $(2k-1)/s$ at the two sides of each jump gives
this bound. Integration by parts therefore implies that for every
continuous function $h$ of bounded variation,
\begin{equation}\label{eq:grid-bv}
 \left|\frac{1}{|\mathcal X_s|}\sum_{v\in\mathcal X_s}h(v)
       -\int_0^1h(v)\,dv\right|
 \le\frac2s\operatorname{Var}(h).
\end{equation}
Here the total masses agree, so that there is no endpoint term.

Let $M_p(x)$ be the proportion of pairs
$(y,z)\in\mathcal X_q\times\mathcal X_r$ satisfying
\eqref{eq:mixed-sections}. Counting its two end intervals on the
$r$-grid has error at most $4/r$. Also
\[
 \operatorname{Var}(\ell_x)=4\min(x,1-x).
\]
Apply \eqref{eq:grid-bv} to the remaining average over $y$. This gives
the useful uniform estimate
\begin{equation}\label{eq:mixed-marginal-error}
 |M_p(x)-f(x)|
 \le\frac{8\min(x,1-x)}q+\frac4r
 \le\frac4q+\frac4r<\frac8p.
\end{equation}

Take $u\in S$. Multiplication by $u$ permutes the other two grids
and preserves the mixed set, hence
$M_p(x_u)=M_p(1/p)$, where $x_u$ is the positive odd representative
of the residue of $u$ modulo $p$, divided by $p$. If $m$ is the least
positive absolute representative of that residue, then
$\min(x_u,1-x_u)=m/p$ and $1\le m\le(p-1)/2$.
Since $1-f(1/p)=2/p-2/p^2$, the coarse part of
\eqref{eq:mixed-marginal-error} yields
\[
 2x_u(1-x_u)\le\frac{18}{p}.
\]
Since $x_u(1-x_u)=(m/p)(1-m/p)\ge m/(2p)$, this implies $m\le18$.

For the stronger assertion retain the first bound in
\eqref{eq:mixed-marginal-error} at both $x_u$ and $1/p$.
The same equality of marginals gives
\begin{align}
 2m(1-m/p)
 &\le 2-2/p+8(m+1)/q+8p/r\notag\\
 &\le 10+(8m+6)/p.\label{eq:mixed-refined-m}
\end{align}
If $6\le m\le18$, rearranging gives
\[
 p\le\frac{2m^2+8m+6}{2m-10}
   =m+9+\frac{48}{m-5}\le63.
\]
The last inequality follows from
\[
 63-\left(m+9+\frac{48}{m-5}\right)
 =\frac{(m-6)(53-m)}{m-5}\ge0.
\]
For $p\ge67$ every element of $\operatorname{pr}_pS$ consequently
has least absolute representative at most $5$. Let $t_0$ be the
largest such representative. If $t_0\ge2$, the square of an element
with representative $t_0$ again belongs to this subgroup, but both
$t_0^2>t_0$ and $p-t_0^2>5\ge t_0$. Its least absolute
representative is therefore larger than $t_0$, a contradiction.
Hence $\operatorname{pr}_pS\subseteq\{\pm1\}$.
The Galois correspondence now gives
$\mathbb Q(\zeta_p)^+\subseteq F^S$ and the stated degree bound.

Finally, the trace-zero endomorphism Hodge structure at an embedding
$j$ has types $(1,-1),(0,0),(-1,1)$, each once, when $d_j=1$.
When $d_j=0$ or $2$ its only type is $(0,0)$, with multiplicity
three. Under extension of coefficients from $K_0$, these Hodge
multiplicities are constant on the embeddings of $F$ above each
embedding of $K_0$. Thus every element of
$\operatorname{Gal}(F/K_0)$ preserves $J$. This group is contained
in $S$, so $F^S\subseteq K_0$ as required.
\end{proof}

\begin{remark}
The theorem gives an obstruction to a coefficient-field descent of
bounded degree as any of the three primes increases, even with the
two smaller primes fixed. It supplies no upper bound on $p$
for a generalized Fermat solution. In particular, the threshold
$67$ is not a bound for the least exponent in a Beal counterexample.
The proof does not assert that $F_{\rm mix}$ is the smallest field
over which the complete Hodge structure descends; it is a necessary
subfield of every such coefficient field.
\end{remark}

\begin{remark}
Independent sign changes in the three prime coordinates always
preserve $J$, so $S$ contains a group of order eight. Exact finite
calculations can compare this lower bound on $|S|$ with its full
stabilizer. Such calculations provide checks on the combinatorics,
but the theorem above uses no finite enumeration.
\end{remark}

\subsection{Repeated primes and a fourth-power exponent}

For the remaining shapes use the same four-weight construction,
with $(1/p,1/q,1/r)$ replaced by $(1/n_1,1/n_2,1/n_3)$.
Let $L$ be their common denominator and put $F=\mathbb Q(\zeta_L)$.
Define $J,S,F_{\rm mix}$ by \eqref{eq:mixed-dj} as before.
Permuting the three exponents merely permutes the four weights.
The following statements therefore hold in every position and for
every smooth complex fibre.

\begin{proposition}\label{prop:mixed-repeated}
For the signature $(p,p,q)$, with distinct odd primes $p,q$,
$L=pq$ and
\[
 S=\{\pm1\}_p\times\{\pm1\}_q,\qquad
 F_{\rm mix}=\mathbb Q(\zeta_p)^+\mathbb Q(\zeta_q)^+,
 \qquad [F_{\rm mix}:\mathbb Q]=\frac{(p-1)(q-1)}4.
\]
Every coefficient field $K_0\subseteq F$ from which the trace-zero
endomorphism Hodge structure descends contains this field.
\end{proposition}

\begin{proof}
Put $h=(q-1)/(2q)$. Modulo integers the four weights have multiset
$h,h,-h+1/p,-h-1/p$. For $j\in(\mathbb Z/pq\mathbb Z)^\times$,
write $a_j=\{jh\}$ and
$\delta_j=\operatorname{dist}(j/p,\mathbb Z)$. Substitution in
\eqref{eq:mixed-dj} gives
\[
 d_j=1\quad\Longleftrightarrow\quad
 \delta_j<a_j<1-\delta_j
 \quad\Longleftrightarrow\quad
 \operatorname{dist}(jh,\mathbb Z)>\delta_j.
\]
The endpoints cannot occur because $p\ne q$. Independent signs in
the two coordinates preserve this condition. In their quotient
take the least positive absolute representatives
$1\le i\le P=(p-1)/2$ and $1\le k\le Q=(q-1)/2$.
Multiplying the second coordinate by $(q-1)/2$ translates the set
without changing its stabilizer in the abelian group. The mixed
set is exactly $\{(i,k):i/p<k/q\}$. Its row and column counts are
$Q-\lfloor qi/p\rfloor$ and $\lfloor pk/q\rfloor$.
If $q>p$, the row counts strictly decrease, so a stabilizer fixes
the $p$ coordinate and preserves
$\{1,\ldots,\lfloor q/p\rfloor\}$ in the $q$ coordinate, the
complement of the first row. If $p>q$, the column counts strictly
increase, so the $q$ coordinate is fixed and the first column
requires preservation of $\{1,\ldots,\lfloor p/q\rfloor\}$ in
the $p$ coordinate.

In either case this is an initial segment of length $m$, with
$1\le m<r/3$, in $\mathbb F_r^\times/\{\pm1\}$ for the larger
prime $r$. A nonidentity multiplier preserving it has least absolute
representative $2\le b\le m$, since it sends $1$ into the segment.
For $n=\lfloor m/b\rfloor+1$ one has $1\le n\le m$ and
$m<bn\le2m<r-m$, so the least absolute representative of $bn$
is outside the segment. This contradiction proves the claimed
stabilizer. The fixed field and its degree follow by the Chinese
remainder theorem. The descent assertion follows from the pure and
mixed adjoint Hodge types used in
Theorem~\ref{thm:mixed-field-growth}.
\end{proof}

\begin{proposition}\label{prop:mixed-fourth}
For the signature $(4,p,q)$, with distinct odd primes $p<q$,
$L=8pq$ and $[F_{\rm mix}:\mathbb Q]\ge(q-1)/2$.
If $q>20$, then in the coordinates modulo $8,p,q$,
\[
 S=\{\pm1\}_8\times\{\pm1\}_p\times\{\pm1\}_q,
 \qquad
 F_{\rm mix}=\mathbb Q(\sqrt2,\zeta_p+\zeta_p^{-1},
                                  \zeta_q+\zeta_q^{-1}),
\]
and $[F_{\rm mix}:\mathbb Q]=(p-1)(q-1)/2$.
Every coefficient field $K_0\subseteq F$ from which the trace-zero
endomorphism Hodge structure descends contains $F_{\rm mix}$.
\end{proposition}

\begin{proof}
Independent signs again preserve $J$. Quotient by their group $U$,
and use odd positive representatives $x=a/p$, $y=b/q$, together
with the two layers $z=1/4,3/4$ modulo $8$. Substitution in
\eqref{eq:mixed-dj} gives the following \emph{pure} intervals:
\begin{align*}
 C_{1/4}(x)&=\{y\in(0,1):3/4<x+y<5/4,\ |x-y|<3/4\},\\
 C_{3/4}(x)&=\{y\in(0,1):1/4<x+y<7/4,\ |x-y|<1/4\}.
\end{align*}
No grid point is an endpoint: clear denominators and reduce modulo
$p$. Reflection $y\mapsto1-y$ interchanges these intervals, whose
common width is $w(x)=\min(2x,1/2,2(1-x))$. The consecutive integer
block $I_x=qC_{3/4}(x)\cap\mathbb Z$ represents both pure fibres:
its odd elements give the $3/4$ layer, and its even elements,
reflected by $n\mapsto q-n$, give the $1/4$ layer. There is no
repetition modulo signs within a layer. The sum of the fibre sizes
is therefore $|I_x|$.

Consider first a stabilizer in $G/U$ moving only the $q$ coordinate,
represented by $v\in\mathbb F_q^\times$. It preserves both fibres
at $x=1/p$, so their square sums in $\mathbb F_q$ are fixed under
multiplication by $v^2$. These sums are not both zero. Indeed,
write $I_{1/p}=\{l,\ldots,u\}$, $m=u-l+1$ and $c=(l+u)/2$.
For $p\ge5$ this block comes from
$(q(1/4-1/p),q(1/4+1/p))\subset(0,q/2)$, of length $>2$.
For $p=3$ it comes from $(q/12,7q/12)$, and
$l+u<2q/3+1<q$. In both cases
$1\le m\le q-2$ and $0<l+u<q$. The ordinary and alternating
square sums are
\[
 P_2=m\left(c^2+\frac{m^2-1}{12}\right),\qquad
 A_2=\frac{(-1)^u u(u+1)-(-1)^{l-1}(l-1)l}{2}.
\]
For even $m$, $2A_2=(-1)^u m(l+u)\ne0$ modulo $q$.
For odd $m$, $A_2=0$ implies $c^2=-(m^2-1)/4$; if also
$P_2=0$, then $m^2=1$ modulo $q$. The bounds on $m$ force
$m=1$, whose single square is nonzero. Thus the odd and even
square sums cannot both vanish, and $v^2=1$. The subgroup supported
on the $q$ coordinate of $G/U$ consequently injects into $G/S$.
Its order $(q-1)/2$ proves the first assertion.

Now suppose $q>20$. Every stabilizer preserves $x\mapsto|I_x|$,
even when it interchanges the layers. If $p=3$, the $p$ coordinate
modulo signs is trivial. If $p\ge5$, the row $x=1/p$ has width
$2/p$, whereas every other odd representative has width at least
$\min(4/p,1/2)$. The scaled difference is at least
\[
 \min\{2q/p,\ q(1/2-2/p)\}>2.
\]
Integer counts in these intervals differ from their lengths by less
than one. Hence $1/p$ is the unique minimum row, and the $p$
coordinate of every stabilizer is trivial.

If a stabilizer interchanges the layers, its square moves only the
$q$ coordinate and is trivial in $G/U$. Its $q$-representative $v$
therefore satisfies $v^2=1$ or $-1$. If $v^2=1$, the two fibres
at $x=1/p$ have equal sizes and square sums. Equal sizes make $m$
even, whereas equal square sums would make $A_2=0$, a contradiction.

If $v^2=-1$, write $q=4k+1$. Interchange forces every $|I_x|$ to
be even and every $P_2$ to vanish. Choose a central odd row
$x=a/p\in(1/4,3/4)$ and write $\{qx\}=n/p$. Here
$C_{3/4}(x)=(x-1/4,x+1/4)$. Its scaled integer count is even
exactly when $1/4<n/p<3/4$; then
\[
 m=(q-1)/2,\qquad c=\lfloor qx\rfloor+1/2
                    \equiv1/2-n/p\pmod q.
\]
The equation $P_2=0$ gives $c^2=1/16$ modulo $q$, whence
$q\mid4n-p$ or $q\mid3p-4n$. Both integers lie strictly between
$0$ and $2p$. As $q>p$, these conditions permit at most two values
of $n$, and none if $q>2p$. Distinct central odd rows give distinct
$n$. For $p\ge13$ their number is strictly greater than
$p/4-1>2$. For $p<13$, the hypothesis $q>20$ implies $q>2p$,
while at least one central odd row exists. Both cases contradict
the necessary conditions. Hence no layer interchange occurs and
$S=U$. Its fixed field is the compositum of the displayed real
cyclotomic fields; their coprime conductors give the degree.
The descent assertion follows as in
Theorem~\ref{thm:mixed-field-growth}.
\end{proof}

\section{Precise remaining steps toward an unconditional proof}
\label{sec:scope}

Theorem~\ref{thm:conditional-beal} settles the implication from
\eqref{eq:NR3300}. The following are proposed completion inputs for
an unconditional Beal proof, not additional theorems asserted in this
paper. We state their quantifiers and their interfaces with the proved
results so that subsequent work can address a particular missing step.
Different successful routes may replace these targets; they need not
all be established together.

Throughout this section fix one reduced representation for each
candidate, write $n_1,n_2,n_3$ for its reduced exponents and
$N=n_1n_2n_3$, and construct $A$ from this same choice. Candidates
with a diagonal selected signature are already excluded by Fermat's
last theorem. Targets CM, NC and S use this same reduced choice;
the original exponents are bounded afterwards from the unchanged
power values.

\subsection{The direct numerical route}

One sufficient task is to prove \eqref{eq:NR3300} as stated. A less
uniform variant would also suffice: prove that every primitive abc
triple violating the bound lies in an explicitly determined set, and
prove that no member of that set is a primitive three-power sum.
An effective tail estimate with a completely covered finite exceptional
range is one possible way to supply this input.

An ordinary abc assertion with unspecified constants does not provide
this numerical statement. Nor can a finite table of abc examples prove
a universal constant. A claim that the bound holds only on primitive
three-power sums requires an independent mechanism: by
Theorem~\ref{thm:numerical-radical}, that restricted claim is already
equivalent to the desired absence of counterexamples. Rephrasing it
alone is not an advance toward the missing proof.

\subsection{The actual CM branch}

\noindent\textbf{Target CM.}
Find fixed effective $A_{\rm CM},B_{\rm CM}\ge0$ such that every
primitive power candidate, with every non-diagonal reduced signature
and the actual factor $A$ of
Section~\ref{sec:uniform-geometric-height}, satisfies
\[
 A\text{ geometrically CM}\quad\Longrightarrow\quad
 \frac{h_F(A)}{\dim A}
 \le A_{\rm CM}\log(4N)+B_{\rm CM}.
\]
It would suffice to prove this for a specified choice of reduced
signature for each candidate, provided that the selection and its
coverage were established.

Corollary~\ref{cor:height-reduction} would then bound the whole CM
branch effectively. A proof using a CM height formula must identify
the actual multiplication algebra and the relevant CM types and
conductors. If it passes to a maximal-order model, it must retain the
normalized height cost of the isogeny. The abelianity required by an
abelian CM formula must be established for the indicated field.
Appendix~\ref{app:cm-galois} gives a precise abstract criterion; it
does not verify those hypotheses in every intended specialization.

The proposed sharp values $H<450.5,425,338$, and the resulting
original-exponent ceiling $649$, belong to a stronger version of this
unfinished branch. Their terminal interval checks are available in
the research audit, but are not a proof of Target CM. The first task
is a correct effective comparison on the same object; optimizing its
constant is a subsequent task.

\subsection{Non-CM candidates and coverage of the remaining support}

\noindent\textbf{Target NC.}
Find fixed effective constants $M_*,C,T\ge1$ and
$0<\delta,\eta<1/2$, such that every remaining non-CM candidate
with $m=\min_i n_i>M_*$ satisfies at least one of the following:
\begin{align*}
 \frac{h_F(A)}{\dim A}&\le C N^{1/2-\delta};\\
 W&\le T N^{1/2-\eta};\\
 \mathcal W(S_f)&\le\frac{TH}{(1+\log H)^{2+\eta}}.
\end{align*}
Here $W$ is the external radical of Section~\ref{sec:varying-support},
and $S_f$ is exactly the double-obstruction set of
Theorem~\ref{thm:mass-obstruction}. These are different support
quantities, with different proved consequences.

The first alternative yields a height bound by
Proposition~\ref{prop:subpower-height-reduction}, the second by
Corollary~\ref{cor:sa-finite}, and the third by
Corollary~\ref{cor:st-classgroup}. Taking the maximum of the three
bounds would treat this entire large-minimum-exponent region.
Proving the third alternative on all remaining candidates, without
using either of the first two, would also be sufficient. What is
missing is a proof of this coverage, or another explicitly stated
cover by families with effective bounds.

The local-to-global route has already supplied the complete valuation
mass outside $S_f$. The outstanding estimate concerns the primes where
both first-level class-group obstructions remain. The untwisting field
$D$ of degree at most $576$ over $\Q$ does not make its discriminant,
or the changing division fields in the obstruction, uniformly bounded.
Likewise, the independent marked maps do not by themselves imply
independence of the relevant class-group quotients. Those arithmetic
statements would require their own proofs.

A proposed bounded-degree coefficient descent must also respect
Section~\ref{sec:mixed-field}. Its field-degree lower bounds are
unconditional constraints on such a proposal, not a supplied upper
bound. For instance an actual degree-$D$ descent in the three-prime
case would imply $r\le4D+1$; neither the descent nor a uniform $D$
is proved here. The Hodge results address three shapes, whereas
Target NC must cover all assigned non-diagonal shapes, including any
with repeated fourth-power positions.

\subsection{A bounded minimum exponent is still a varying-exponent problem}

\noindent\textbf{Target S.}
For every $d\in\{4\}\cup\{\text{odd primes}\}$ with $d\le M_*$,
find an effective bound $B_{\rm small}(d)$ such that each remaining
non-CM primitive power candidate with
$\min(n_1,n_2,n_3)=d$ has
\[
 H\le B_{\rm small}(d).
\]
Known complete signature exclusions may be removed from this target
with their signs and ranges stated explicitly.

Only finitely many $d$ occur, but the other two exponents, the bases,
and the prime support still vary. Finiteness for each fixed full
signature does not supply $B_{\rm small}(d)$. The point of keeping
this target separate is to prevent an argument for
$m\longrightarrow\infty$ from leaving the low-minimum-exponent
families untreated. Target CM, Target NC and these finitely many
Target S bounds would together provide a uniform effective height
bound for every counterexample.

\subsection{The final finite exclusion}

\noindent\textbf{Target F.}
Suppose the preceding route, or another complete route, supplies
$H\le B$. Choose a certified integer $M\ge e^B$ and form the finite
set
\[
 \mathcal P(M)=\{x^n:x\ge2,\ n\ge3,\ x^n\le M\}.
\]
Prove that there are no $a,b,c\in\mathcal P(M)$ with
$a+b=c$ and $\gcd(a,b)=1$.

A proof may combine exact enumeration, published classifications,
modular sieves and mathematical exclusions. It must cover the whole
range and all additive positions. The search in
Section~\ref{app:numerical-radical} cannot automatically serve as this
terminal: its boxes were derived under \eqref{eq:NR3300}. Reuse
requires a proof that every newly bounded candidate lies in those
boxes, or a new exhaustive exclusion of the enlarged range.
Effective computability alone makes no claim about feasible runtime.

Thus the precise unfinished geometric--arithmetic route is
\[
 \text{Targets CM, NC and S}
 \ \Longrightarrow\ \text{uniform effective height bound}
 \ \xrightarrow{\text{Target F}}\ \text{Beal}.
\]
The completed numerical route is instead
\[
 \eqref{eq:NR3300}
 \ \xRightarrow{\text{Section~\ref{app:numerical-radical}}}\
 \text{Beal}.
\]
Keeping both routes explicit identifies the present claim and the
remaining work without changing the research objective.

\subsection*{Reproducibility and preparation}

The proof of the conditional theorem, all supporting mathematical
proofs, and the external theorem inputs are in the text. The companion archive identified in
Appendix~\ref{app:computational-materials} contains the complete finite-search manifest,
generator, exact verifiers, logs, symbolic identity checks, and
character-grid checks. The broader audit preserves the source
corpus, excluded claims and proof dependencies for further work.
Finite diagnostic grids do not replace proofs over unbounded
parameters, and no Lean formalization of this manuscript has been
produced.

\subsection*{Disclosure of generative AI use and author contributions}

This is a predominantly AI-generated research project, rather than a
human-written study for which AI was used only to edit the language.
The overwhelming majority of the mathematical exploration, proposed
constructions, derivations, proof drafting, literature searches,
computational implementation, AI-assisted cross-checking, and
preparation of this manuscript was performed by AI systems, primarily
OpenAI ChatGPT and its research agents. My principal contributions
were to formulate the research objective and to design and direct a
structured workflow for AI-assisted research. This workflow emphasized
top-down proof planning, explicit proof obligations, adversarial
counterexample testing, AI-assisted cross-checks, and reproducible
computational certificates. I also provided high-level strategic
guidance, questioned proposed approaches, redirected the investigation,
and organized the work for dissemination.

The verification reported here consists of the mathematical arguments,
AI-assisted checks, and reproducible computations specified in the
text and supplements. I do not represent these checks as independent
human verification of every proof or reference, nor as external peer
review or full formal verification. AI systems are not listed as
coauthors. As the named author, I understand that responsibility for
the contents of the manuscript, including errors introduced by AI,
rests with me. The accompanying audit distinguishes candidate
original refinements from derived results and records the outstanding
proof obligations.

\appendix
\section{A precise Galois criterion for a quadratic CM algebra}
\label{app:cm-galois}

An abelian variety with geometric complex multiplication need not have an
abelian CM field over $\mathbb Q$. The following criterion identifies the
extra input required in the cyclic-cover argument.

\begin{proposition}\label{prop:quadratic-cm-galois}
Let $B/\mathbb Q$ be an abelian variety of dimension $d$, and let
$F_0\subset\overline{\mathbb Q}$ be an abelian extension of degree $d$.
Suppose there is an embedding
$i:F_0\hookrightarrow\operatorname{End}^0(B_{\overline{\mathbb Q}})$
such that
\[
 {}^\sigma i(a)=i(\sigma a)
 \quad(a\in F_0,\ \sigma\in G_{\mathbb Q}).
\]
Suppose a $G_{\mathbb Q}$-stable subfield
$E\subset\operatorname{End}^0(B_{\overline{\mathbb Q}})$ contains
$i(F_0)$, has degree two over $F_0$, and acts with rank one on
$H_1(B(\mathbb C),\mathbb Q)$. For $g\in G_0=\operatorname{Gal}(F_0/\mathbb Q)$,
let $d(g)$ be its multiplicity on $\operatorname{Lie}(B)\otimes\overline{\mathbb Q}$.
Assume $d(1)=1$ and put $J_0=\{g:d(g)=1\}$.
Then $E/\mathbb Q$ is Galois and is a central extension of $G_0$ by
a group of order two. The action of $G_{\mathbb Q}$ on $E$ is the
natural restriction action after any embedding $E\hookrightarrow
\overline{\mathbb Q}$ extending the specified embedding of $F_0$.
Both lifts of every element of $J_0$ are central in
$\operatorname{Gal}(E/\mathbb Q)$.

In particular, $E/\mathbb Q$ is abelian if either
\begin{enumerate}
\item the images of $J_0$ span a subspace of codimension at most one
in $G_0/2G_0$; or
\item $|J_0|>|G_0|/4$.
\end{enumerate}
\end{proposition}

\begin{proof}
Let $\rho:G_{\mathbb Q}\to\operatorname{Aut}_{\mathbb Q}(E)$ be the
action on endomorphisms. Its restriction to $F_0$ is surjective onto
$G_0$. The quadratic involution $\tau$ of $E/F_0$ is also an
automorphism of $E$. Thus $E$ has at least $2d=[E:\mathbb Q]$
automorphisms, proving normality. Put
$\Gamma=\operatorname{Gal}(E/\mathbb Q)$. The kernel of
$\Gamma\to G_0$ is $\langle\tau\rangle$ and is central, since a
normal group of order two is central.

Fix an embedding of $E$ in $\overline{\mathbb Q}$ extending the
one on $F_0$. Rank one on homology implies that every embedding
of $E$ occurs at most once on the tangent space. Let
$\Phi\subset\Gamma$ be the set of embeddings which do occur.
For $\sigma\in G_{\mathbb Q}$ put $s=\sigma|_E$. Applying
$\sigma$ to the matrices of the tangent representation gives
\begin{equation}\label{eq:cm-tangent-spectrum}
 s\Phi=\Phi\rho(\sigma).
\end{equation}
Indeed, the eigenvalues of the conjugated matrix of $a\in E$ are
$\sigma(\phi(a))$ on the left and $\phi(\rho(\sigma)a)$ on the
right. These identities hold for every $a$ and hence identify the
sets of characters.

There is a unique $\phi_0\in\Phi\cap\{1,\tau\}$ because
$d(1)=1$. Compare the two sides of
\eqref{eq:cm-tangent-spectrum} in the fiber above $s|_{F_0}$:
\[
 s\phi_0=\phi_0\rho(\sigma).
\]
Since $\phi_0$ is central, $\rho(\sigma)=s$. Consequently
$s\Phi s^{-1}=\Phi$ for every $s\in\Gamma$.
If $g\in J_0$, its two lifts form a conjugation-invariant fiber,
because $G_0$ is abelian. Exactly one of its lifts belongs to
$\Phi$, so that lift is fixed by every conjugation. The other
differs by the central element $\tau$ and is central as well.

The commutator therefore defines an alternating bilinear map
\[
 b:(G_0/2G_0)\times(G_0/2G_0)\longrightarrow\mathbb F_2.
\]
It is independent of the chosen lifts because the kernel is
central. It kills squares because the kernel has exponent two.
Every element of $J_0$ maps to the radical of $b$. A nonzero
alternating form has rank at least two. Its radical therefore
has codimension at least two and occupies at most a quarter of
$G_0$. Either hypothesis in the last assertion forces $b=0$,
which is exactly the assertion that $\Gamma$ is abelian.
\end{proof}

\begin{proposition}\label{prop:split-cm-galois}
In the preceding setting replace $E$ by a $G_{\mathbb Q}$-stable
algebra $T\simeq F_0\times F_0$, containing $F_0$ diagonally,
which acts with rank one on homology. If $d(1)=1$, the two
idempotents of $T$ are defined over $\mathbb Q$, and the action
of $G_{\mathbb Q}$ on $T$ is the componentwise natural action
on $F_0$.
\end{proposition}

\begin{proof}
An automorphism restricting to $g$ on diagonal $F_0$ applies $g$
to both components and may additionally exchange them. Compare
the tangent-character multisets after applying $\sigma$, as in
\eqref{eq:cm-tangent-spectrum}. Above the embedding
$g=\sigma|_{F_0}$, the left side selects the same component
as the unique character above the identity embedding. The right
side selects its exchanged component if the exchange occurs.
The two characters are distinct, so an exchange is impossible.
Both idempotents are consequently Galois invariant.
\end{proof}

\begin{remark}
The proposition requires a stable quadratic endomorphism algebra,
the natural Galois action on $F_0$, and a mixed identity slot.
It is not a consequence of geometric complex multiplication
and a cyclotomic action alone. In an application to a cyclic
cover one must prove these hypotheses for the actual rational
factor $B$, and verify the stated condition on $J_0$.
\end{remark}

\section{Computational materials and proof boundaries}
\label{app:computational-materials}

The companion archive for Version 1.4 is identified by the Zenodo
record \url{https://zenodo.org/records/24963652}. The computational
materials are in \texttt{source/anc/} of the companion ZIP; the
\texttt{computations/} subdirectory contains the following reproducible
components. They serve different purposes.

\begin{enumerate}
\item \texttt{verify\_geometric.py} evaluates the four rational weights
and every primitive character for the $50$ nondiagonal sorted
signatures on the labels $3,4,5,7,11,13$. Its $5228$ character checks
verify the Bernoulli identity, the dimension, the five closed formulas
for $\kappa$, and the sample minimum $1/48$. The universal formulas
and the minimum over all signatures are proved in
Theorem~\ref{thm:uniform-geometric-height}. This program does not
verify a statement about N\'eron lattices.

\item \texttt{mixed\_hodge\_verify.py} compares the four-weight
character formula with the three-dimensional grid criterion. The full
run uses all $120$ triples from
\[
 \{3,5,7,11,13,17,19,23,29,31\}
\]
and the four additional triples
\[
 (37,41,43),\quad(47,53,59),\quad(67,71,73),\quad(101,103,107).
\]
It checks $243998$ positive odd grid points and $1951984$ primitive
characters, and determines the complete stabilizer for every listed
triple. In these samples the stabilizer is exactly the group of eight
independent sign changes. Equality with that group is not asserted as
a general theorem. The field-growth theorem has an independent
unbounded-parameter proof.

\item \texttt{mixed\_hodge\_shapes\_verify.py} supplies separate
checks for the repeated-odd and one-fourth signatures. Using the
$13$ odd primes at most $43$, it evaluates $189144$ primitive
characters for $156$ ordered repeated signatures and $78$ fourth
signatures, and exhaustively computes each finite stabilizer.
These $234$ samples check the direct four-weight formula against
Propositions~\ref{prop:mixed-repeated} and~\ref{prop:mixed-fourth};
the proofs of both propositions apply to all primes.

\item \texttt{kummer\_verify.py} checks the marked point identities,
twist roots, quotient and duplication maps, and pullbacks of the
invariant differentials symbolically. Its finite arithmetic also
checks all $216$ triples of divisors of $12$ in the degree lower-bound
formula, the $12$ tame valuation residue classes, and the integer
inequalities in the height gap. Its certificate reports $55$ named
checks. These calculations do not certify the local formal-group or
class-field theory arguments, whose proofs are in the text.

\item \texttt{generate\_jobs.py}, \texttt{verify\_radical.cpp}, and
\texttt{replay\_radical.py} perform the proof-dependent finite search
of Section~\ref{app:numerical-radical}. The Python driver verifies
the entire signature list, exact height bounds, base ranges and pair
counts, builds the two root variants, runs an independent small-box
oracle, and executes both full replays. Files
\texttt{all\_bounds.json} and \texttt{jobs.tsv} record all bounds and
all nonempty searches. The two result logs include every exact hit;
\texttt{radical\_certificate.json} records checksums, counts, versions,
and measured times. Zero primitive hits refers to this complete
manifest only.
\end{enumerate}

Python's standard library suffices for the geometric, Hodge, and
manifest calculations. The symbolic Kummer checks additionally use
SymPy. The finite search needs a C++17 compiler supporting unsigned
$128$-bit integers. No Sage, Magma, PARI/GP, numerical root finder,
external database, or proof assistant is required to rerun these
supplementary programs. Their mathematical literature inputs are
listed explicitly in the manuscript and are not recreated by the
programs.

The research audit supplied separately also retains an old exact
interval calculation for $16$ endpoints of a proposed CM upper-bound
argument. That calculation is excluded from the proof-dependent
supplement: it checks only the terminal inequalities, and the sharp
upstream CM argument is not among the certified results of this paper.

\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}